\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Large equilibria of identical charges on the sphere miss optimal packing by a fixed fraction}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\D}{\mathcal{D}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{d}

\title{Large equilibria of identical charges on the sphere\\ miss optimal packing by a fixed fraction}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that every equilibrium of sufficiently many identical charges
on the sphere with Riesz exponent $-2<s<2$, stable or not, has two
charges closer than the optimal packing distance by at least a fixed
fraction.
Here $s=1$ is Coulomb repulsion (the Thomson problem), $s=0$ is logarithmic
repulsion, uniform external fields are allowed, and the fraction and the
minimum number of charges, depending only on $s$, are not explicit.
Hence no equilibrium sequence is asymptotically optimal for the Tammes
problem of maximizing minimal distance.
The same holds for relative equilibria of identical point vortices,
settling for large numbers and equal strengths a question studied
by Newton and Sakajo.
The proof tests force balance against smooth vector fields at the scale
of maximal density defect.
The main theorem, which compares with the spacing of the ideal triangular
lattice, is proved in Lean. The results on optimal packings and on vortices
are proved in Lean from one cited bound, due to Habicht and van der Waerden.

This work has not yet been reviewed by experts. The proofs, the Lean
formalization, the text and the reviews were produced by AI models from
OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

Let $\Sph\subset\R^3$ be the unit sphere, with geodesic distance
$\dist(x,y)$ and chordal distance $|x-y|$. For $-2<s<2$ put
\[
  \Phi_s(z)=\frac{|z|^{-s}}{s}\ (s\ne0),\qquad \Phi_0(z)=-\log|z|,
  \qquad\text{so that}\qquad \nabla\Phi_s(z)=-\frac{z}{|z|^{s+2}}
\]
for all $s$. A configuration $X\subset\Sph$ of $N$ distinct points is an
\emph{equilibrium in the uniform field} $\Omega\in\R^3$ if
\begin{equation}\label{eq:balance}
  P_x\Big(\frac1N\sum_{y\in X\setminus\{x\}}\nabla\Phi_s(x-y)+\Omega\Big)=0
  \qquad(x\in X),\qquad P_x=I-x\otimes x ,
\end{equation}
where $P_x$ is the orthogonal projection onto the tangent plane at $x$.
These are exactly the critical points on $(\Sph)^N$, stable or not, of the energy
\[
  \frac1{2N}\sum_{x\ne y}\Phi_s(x-y)+\sum_{x\in X}\Omega\cdot x ,
\]
the first sum over ordered pairs in $X$. With $\Omega=0$, $s=1$ is the
Thomson problem for electrons, $s=0$ the logarithmic energy and $s=-1$
minus the sum of distances, so that minimizing the energy maximizes that sum.

Write $\dist(X)=\min_{x\ne y}\dist(x,y)$ and let $\dist_N^*$ be the largest
value of $\dist(X)$ over $N$-point sets (the Tammes problem). Put
\[
  b=\frac{\sqrt3}{2},\qquad h_N=\Big(\frac{4\pi}{bN}\Big)^{1/2},
\]
the side of a triangular lattice with $N$ points per area $4\pi$. The
bound of Fejes T\'oth~\cite{FejesToth43} and the construction of Habicht
and van der Waerden~\cite{HabichtvdW51} give $\dist_N^*/h_N\to1$.

\begin{theorem}\label{thm:main}
For each $s\in(-2,2)$ there are $c_s>0$ and $N_s$ such that for every
$N\ge N_s$, every $\Omega\in\R^3$ and every solution $X$ of
\eqref{eq:balance},
\[
  \dist(X)\le(1-c_s)\,h_N .
\]
\end{theorem}

\begin{corollary}\label{cor:packing}
For each $s\in(-2,2)$ and all sufficiently large $N$, depending on $s$, every
solution $X$ of \eqref{eq:balance} has $\dist(X)\le(1-c_s/2)\,\dist_N^*$. The same
bound, with the same factor, holds for the minimal chordal distances.
\end{corollary}

For identical point vortices of strength $\Gamma\ne0$ on $\Sph$ the
equations of motion are
\[
  \dot x=\frac{\Gamma}{2\pi}\sum_{y\ne x}\frac{y\times x}{|x-y|^2}
  =-\frac{\Gamma}{2\pi}\,x\times\sum_{y\ne x}\nabla\Phi_0(x-y)\qquad(x\in X).
\]
A relative equilibrium rotates rigidly, $\dot x=\varpi\times x$, about a
fixed axis; $\varpi=0$ gives a fixed equilibrium. Taking the cross
product with $x$ shows that this is \eqref{eq:balance} with $s=0$ and
$\Omega=-2\pi\varpi/(N\Gamma)$.

\begin{corollary}\label{cor:vortex}
For $N$ large, every relative equilibrium of $N$ identical point vortices
on the sphere has two vortices at geodesic distance at most
$(1-c_0/2)\,\dist_N^*$. In particular, for $N$ large no optimal spherical
packing is a relative equilibrium of identical vortices.
\end{corollary}

Figure~\ref{fig:ratio} shows the ratio $\dist(X)/h_N$ for computed energy minima.

Newton and Sakajo~\cite{NewtonSakajo} asked whether optimal packings of
circles on the sphere are relative equilibria of point vortices, allowing
the strengths to be chosen, and examined $3\le N\le24$: the cases $N\le12$ and
$N=24$, then solved rigorously, and computed packings for $13\le N\le23$. Corollary~\ref{cor:vortex}
answers the equal-strength question for all large $N$; it says nothing
about unequal strengths.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\draw (0,0) rectangle (10,5.2);
\draw (0.57,0) -- (0.57,0.1) node[below=4pt] {\small $50$};
\draw (2.342,0) -- (2.342,0.1) node[below=4pt] {\small $100$};
\draw (4.114,0) -- (4.114,0.1) node[below=4pt] {\small $200$};
\draw (5.886,0) -- (5.886,0.1) node[below=4pt] {\small $400$};
\draw (7.658,0) -- (7.658,0.1) node[below=4pt] {\small $800$};
\draw (9.43,0) -- (9.43,0.1) node[below=4pt] {\small $1600$};
\draw (0,0.0) -- (0.1,0.0) node[left=4pt] {\small $0.75$};
\draw (0,0.929) -- (0.1,0.929) node[left=4pt] {\small $0.80$};
\draw (0,1.857) -- (0.1,1.857) node[left=4pt] {\small $0.85$};
\draw (0,2.786) -- (0.1,2.786) node[left=4pt] {\small $0.90$};
\draw (0,3.714) -- (0.1,3.714) node[left=4pt] {\small $0.95$};
\draw (0,4.643) -- (0.1,4.643) node[left=4pt] {\small $1.00$};
\node at (5,-0.95) {number of points $N$};
\node[rotate=90] at (-1.25,2.6) {$\dist(X)/h_N$};
\draw[blue] (0.57,3.343) -- (2.342,3.343) -- (4.114,2.971) -- (5.886,2.786) -- (7.658,2.544) -- (9.43,2.433);
\fill[blue] (0.57,3.343) circle (0.07);
\fill[blue] (2.342,3.343) circle (0.07);
\fill[blue] (4.114,2.971) circle (0.07);
\fill[blue] (5.886,2.786) circle (0.07);
\fill[blue] (7.658,2.544) circle (0.07);
\fill[blue] (9.43,2.433) circle (0.07);
\draw[blue] (0.3,1.4) -- (0.9,1.4);
\fill[blue] (0.6,1.4) circle (0.07);
\node[right] at (1,1.4) {\small $s=1$ (Coulomb)};
\draw[red!70!black] (0.57,3.25) -- (2.342,3.343) -- (4.114,3.046) -- (5.886,2.749) -- (7.658,2.544) -- (9.43,2.396);
\fill[red!70!black] (0.510,3.190) rectangle (0.630,3.310);
\fill[red!70!black] (2.282,3.283) rectangle (2.402,3.403);
\fill[red!70!black] (4.054,2.986) rectangle (4.174,3.106);
\fill[red!70!black] (5.826,2.689) rectangle (5.946,2.809);
\fill[red!70!black] (7.598,2.484) rectangle (7.718,2.604);
\fill[red!70!black] (9.370,2.336) rectangle (9.490,2.456);
\draw[red!70!black] (0.3,0.9) -- (0.9,0.9);
\fill[red!70!black] (0.540,0.840) rectangle (0.660,0.960);
\node[right] at (1,0.9) {\small $s=0$ (logarithmic)};
\draw[green!50!black] (0.57,3.12) -- (2.342,2.99) -- (4.114,2.544) -- (5.886,2.117) -- (7.658,1.374) -- (9.43,0.891);
\fill[green!50!black] (0.490,3.070) -- (0.650,3.070) -- (0.57,3.210) -- cycle;
\fill[green!50!black] (2.262,2.940) -- (2.422,2.940) -- (2.342,3.080) -- cycle;
\fill[green!50!black] (4.034,2.494) -- (4.194,2.494) -- (4.114,2.634) -- cycle;
\fill[green!50!black] (5.806,2.067) -- (5.966,2.067) -- (5.886,2.207) -- cycle;
\fill[green!50!black] (7.578,1.324) -- (7.738,1.324) -- (7.658,1.464) -- cycle;
\fill[green!50!black] (9.350,0.841) -- (9.510,0.841) -- (9.43,0.981) -- cycle;
\draw[green!50!black] (0.3,0.4) -- (0.9,0.4);
\fill[green!50!black] (0.520,0.350) -- (0.680,0.350) -- (0.6,0.490) -- cycle;
\node[right] at (1,0.4) {\small $s=-1$ (minus the sum of distances)};
\draw[dashed] (0,4.643) -- (10,4.643);
\end{tikzpicture}
\caption{Minimal geodesic distance divided by $h_N$ for numerically computed
local minima of the energy, the largest value found from four random starts
($N\le400$) or two ($N\ge800$). These are uncertified computations for
illustration only. The dashed line is the limit of $\dist_N^*/h_N$;
Theorem~\ref{thm:main} says that for each $s$ every equilibrium stays below
$1-c_s$ for large $N$.}
\label{fig:ratio}
\end{figure}

Much is known about the separation of \emph{minimizers} from below.
Separation of order $N^{-1/2}$ goes back to Dahlberg~\cite{Dahlberg78}
for the Coulomb energy and to Rakhmanov, Saff and Zhou~\cite{RSZ94,RSZ95} for
the logarithmic energy, where Dragnev~\cite{Dragnev02} improved the
constant; for other Riesz energies, Kuijlaars, Saff and Sun~\cite{KSS07} and Dragnev
and Saff~\cite{DragnevSaff07} proved it for ranges of $s$, and Brauchart,
Dragnev and Saff~\cite{BDS14} for minimizers in external fields that are
potentials of suitable signed measures. For the logarithmic energy,
Etayo~\cite{Etayo26} proved an explicit bound for local minimizers and
improved the constant for global ones. Bilyk, Kryvonos, Matzke and
Saff~\cite{BKMS26} showed, for $0\le s<2$, that a point minimizing the
potential of $N$ others lies at distance at least a positive multiple of $N^{-1/2}$ from each
of them, so it suffices that no single point can be moved to lower the
energy. Concurrently, Ji, Xie and Yang~\cite[Theorem~1]{JXY26} proved
under this single-point condition that both the separation and the
covering radius are of order $N^{-1/2}$ for all $s>-2$, and the analogue
on spheres of every dimension at least two.
These results bound $\dist(X)$ below by a multiple of $h_N$; they do not
decide whether the best multiple is $1-o(1)$, even for minimizers.
Theorem~\ref{thm:main} bounds $\dist(X)$ above by a fixed fraction of
$h_N$ and applies to every equilibrium, not only to minimizers, so it
cannot come from energy comparisons.

\subsection*{The idea}
Suppose the separation is $(1-u)h_N$ with $u\to0$. Euler's formula does not
allow a perfect triangular lattice on the sphere, so it forces a density
defect that is detectable on some scale; at a well-chosen scale the
normalized defects converge to a nonzero distribution $\xi$ on a sphere or in
the plane. The force balance must then be linearized, but the singular
kernel weights close pairs, whose \emph{absolute} distortion may be far
larger than the signed density defect. The key point is that, by the sixfold
symmetry of the triangular lattice, the smoothed close-pair contribution is
to first order a constant times the divergence of the test field, so it
integrates to a negligible amount. In the limit $\xi$ vanishes on the image of
the linearized force operator. On a sphere the spectrum of the kernel then
forces $\xi=0$; in the plane the Fourier multiplier $|k|^{s-2}\,\mathrm i k$
forces $\xi$ to be a polynomial, and the choice of scale excludes polynomial
growth. The range $-2<s<2$ is where the kernel is locally integrable after one
cancellation and where the multiplier is nonzero; neither endpoint is covered.

\section{Setup and proof overview}\label{sec:overview}

Assume Theorem~\ref{thm:main} fails. Then there are $N\to\infty$, fields
$\Omega_N$ and solutions $X_N$ of \eqref{eq:balance} with
$\dist(X_N)\ge t:=h(1-u)$, $h=h_N$, $u=u_N\to0$; increasing $u$ we may
assume $u\ge h$. All constants below depend only on $s$ and on fixed
auxiliary choices (the smoothing kernel, the cutoffs, the test fields and the
exponents $p$ and $a$), never on $N$; ``for large $N$'' refers to this
sequence, along which we pass to subsequences freely.

\begin{enumerate}
\item \emph{Defect measure} (Section~\ref{sec:geometry},
Appendix~\ref{app:area}). A saturated $t$-packing $Y\supset X$ and its
Delaunay triangulation define a measure $\D$ of edge stretch and missing
points with $\D(\Sph)\le Cu$, which controls the density error of the
normalized counting measure $\mu$ of $X$ on every scale, with a signed
improvement. The field is absorbed into a smooth density $f=1+\ell$ with
$\ell\to0$ (Appendix~\ref{app:field}).
\item \emph{Euler scale} (Section~\ref{sec:scale},
Appendix~\ref{app:euler}). On every scale $w$ with $h\ll w\ll1$ some
$w$-disk carries defect at least $c\,hw$. With
$\epsilon=(u+\|\ell\|_\infty)^{1/2}$ this selects a radius $r_0\to0$ with
$h/r_0\lesssim\epsilon$, defect density $\lesssim\epsilon$ on all larger
disks, and a signed density deficit $\gtrsim\epsilon r_0^2$ on one
$r_0$-disk.
\item \emph{Smoothing} (Section~\ref{sec:smoothing},
Appendices~\ref{app:lattice} and~\ref{app:closepairs}). Near every point, $X$ is close to a
triangular lattice in an averaged sense. This gives a smoothed density
$1+\rho$ with $\int|\rho|\lesssim\epsilon w^2$ on $w$-disks, and shows
that replacing the points by $1+\rho$ in the singular symmetric force
form costs little, because the lattice sum of the smoothed close-pair
kernel is proportional to a trace.
\item \emph{Signed scale and limit} (Section~\ref{sec:signed},
Appendix~\ref{app:compact}). Maximize
$w^pH(w)$, where $H(w)$ is the largest signed defect of $\zeta=1+\rho-f$
on $w$-disks and $0<p<\min(1,2-s)$. At the maximizing radius $r$, after
dilation by $1/r$ and division by $\delta=H(r)$, the densities converge to
a nonzero distribution $\xi$ on a sphere or on the plane, with growth
$O(w^{2-p})$ on large disks.
\item \emph{Linearization and the two limits} (Section~\ref{sec:limit},
Appendices~\ref{app:linear} and~\ref{app:plane}). The force balance, tested against smooth
fields, becomes linear in $\zeta$ up to $o(\delta)$. In the limit $\xi$
vanishes on the image of the linearized force operator, and this forces
$\xi=0$, a contradiction.
\end{enumerate}

The obvious route, linearizing around the uniform density at the scale
of Step~2 alone, fails: the absolute lattice distortion near a close pair
can exceed the signed density defect by a large factor, and the signed
defect on one scale does not control smaller scales. Step~3 removes the
first problem and Step~4 the second.

\section{Triangulations and the defect measure}\label{sec:geometry}

Let $Y\supset X$ be a maximal set with pairwise geodesic distances at
least $t$. Every point of $\Sph$ then lies within distance $t$ of $Y$.
Triangulate the polygonal faces of the spherical Delaunay tessellation of
$Y$ by diagonals. All edges have length in $[t,2t)$, all angles lie in
$(\pi/6-Ch^2,5\pi/6+Ch^2)$, all degrees $k_p$ are at most $12$, and
$\sum_{p\in Y}(6-k_p)=12$ (Lemma~\ref{lem:delaunay}). For $p\in Y$ put
\[
  E_p=\sum_{z\sim p}\Big(\frac{\dist(z,p)}{t}-1\Big)\ge0,\qquad
  \D=h^2\Big(\sum_{p\in Y}E_p\delta_p+\sum_{p\in Y\setminus X}\delta_p\Big),
  \qquad \mu=bh^2\sum_{x\in X}\delta_x ,
\]
where $z\sim p$ runs over the triangulation neighbors of $p$. Thus $\mu(\Sph)=4\pi$. Write $\dd A$
for area and $B(z,l)$ for geodesic disks. A function $g$ is an
\emph{$l$-test} if it is supported in some $B(z,l)$ and
$\|\nabla^jg\|_\infty\le l^{-j}$ for $j=0,1,2$; put $B^+=B(z,3l)$.

\begin{proposition}[Density estimates]\label{prop:density}
There are $c,C>0$ such that for large $N$, every $l\in[h,1]$ and every
$l$-test $g$,
\begin{align}
  \D(\Sph)&\le Cu, \label{eq:Dtotal}\\
  \Big|\int g\,(\dd\mu-\dd A)\Big|&\le C\big(\D(B^+)+ul^2+h^2\big),
  \label{eq:abs}\\
  \int g\,(\dd\mu-\dd A)&\le -c\int g\,\dd\D+C\Big(ul^2+h^2+\frac hl\,\D(B^+)\Big)
  \quad\text{if }g\ge0. \label{eq:signed}
\end{align}
\end{proposition}

The proof, in Appendix~\ref{app:area}, rests on a stable Fejes T\'oth
inequality for Voronoi cells, $a_p-b-G'(6)(k_p-6)\ge cE_p-Ch^2$, where
$a_pt^2$ is the Voronoi area of $p$ and $G(k)=\frac k4\tan\frac\pi k$
(Lemma~\ref{lem:cell}); summing it with $\sum(6-k_p)=12$ gives
\eqref{eq:Dtotal}. For \eqref{eq:signed} the weighted degree term
$\sum g(p)(k_p-6)$ is rewritten through angle deficits and costs only
$h^2+(h/l)\D(B^+)$.

The field is absorbed as follows (Appendix~\ref{app:field}). Along the
sequence $\Omega_N\to0$. With $a_{1,s}=2^{1-s}/((2-s)(4-s))>0$, the
density $f=1+\ell$, $\ell(y)=-\Omega\cdot y/a_{1,s}$, has mass $4\pi$
and potential $\int\Phi_s(x-y)f(y)\,\dd A(y)=\mathrm{const}-4\pi\Omega\cdot x$
on $\Sph$. Since $\mu$ has weight $4\pi/N$ per point, \eqref{eq:balance}
says exactly that the tangential force of $\mu-f\,\dd A$ vanishes at every
site, self-interaction omitted:
\begin{equation}\label{eq:balance2}
  P_x\Big(\int_{y\ne x}\nabla\Phi_s(x-y)\,\dd\mu(y)
  -\int\nabla\Phi_s(x-y)f(y)\,\dd A(y)\Big)=0\qquad(x\in X),
\end{equation}
the second integral taken as a principal value when $s\ge1$.

\section{A scale selected by Euler's formula}\label{sec:scale}

For $w>0$ put $D(w)=\sup_{z\in\Sph}w^{-2}\D(B(z,w))$.

\begin{proposition}\label{prop:euler}
There are $c,w_*>0$ such that for large $N$ and all $w\in[h,w_*]$,
$D(w)\ge c\,h/w$.
\end{proposition}

The proof is in Appendix~\ref{app:euler}. If $D(w)<\eta h/w$ with $\eta$
small, one cuts the triangulation into classes of diameter $O(w)$
whose boundaries cross little stretch; the integer
$\sum_{p}(6-k_p)$ over each class is then $O(\eta+w^2)$, hence zero,
contradicting Euler's formula. The choice of boundaries is a finite selection
of offsets, checked in Lean (Section~\ref{sec:verification}).

Put $\epsilon=(u+\|\ell\|_\infty)^{1/2}$, so $\epsilon\to0$,
$\epsilon\ge h^{1/2}$ and $u+\|\ell\|_\infty=\epsilon^2$. Let $r_0$ be the
largest dyadic radius $2^{-m}\le1$ with $D(r_0)\ge\epsilon$.

\begin{corollary}\label{cor:scale}
For large $N$, $r_0\to0$, $h/r_0\le C\epsilon$, and
\begin{equation}\label{eq:abovescale}
  \D(B(z,w))\le C\epsilon w^2\qquad(w\ge r_0,\ z\in\Sph).
\end{equation}
Moreover some smooth $g$ with $0\le g\le1$, $g=1$ on a disk $B(z_0,r_0)$,
supported in $B(z_0,2r_0)$ and with $\|\nabla^jg\|\le Cr_0^{-j}$, satisfies
\begin{equation}\label{eq:deficit}
  \int g\,(\dd\mu-f\,\dd A)\le-c\,\epsilon r_0^2 .
\end{equation}
\end{corollary}

\begin{proof}
Proposition~\ref{prop:euler} at $w=c'h/\epsilon$, which lies in
$[h,w_*]$ for large $N$ because $\epsilon\to0$ and $h/\epsilon\le h^{1/2}$,
gives $D(w)\ge c\epsilon/c'\ge4\epsilon$ if $c'\le c/4$. Let $w''\in[w,2w)$ be
dyadic. Since $B(z,w)\subset B(z,w'')$, $D(w'')\ge(w/w'')^2D(w)\ge
D(w)/4\ge\epsilon$, so $r_0\ge w''\ge w$ and $h/r_0\le\epsilon/c'$. Since $D(r_0)\le\D(\Sph)/r_0^2\le Cu/r_0^2$, we get
$r_0^2\le Cu/\epsilon\le C\epsilon$. For $w\ge r_0$ let $w'\in[2w,4w)$ be
dyadic; $w'>r_0$, so $D(w')<\epsilon$ if $w'\le1$, while
$\D(B(z,w))\le\D(\Sph)\le C\epsilon^2$ otherwise; this gives
\eqref{eq:abovescale}. Finally pick $z_0$ with
$\D(B(z_0,r_0))\ge\frac12\epsilon r_0^2$ and apply \eqref{eq:signed} to $g/C$
with $l=2r_0$: the error terms are $ur_0^2\le\epsilon^2r_0^2$,
$h^2\le C\epsilon^2r_0^2$ and $(h/r_0)\D(B(z_0,6r_0))\le C\epsilon^2r_0^2$,
and $|\int g\ell\,\dd A|\le C\epsilon^2r_0^2$.
\end{proof}

\section{Smoothing near the triangular lattice}\label{sec:smoothing}

For $r\in[r_0,1]$ we dilate by $1/r$: the sphere $\Sph_r$ has radius
$1/r$ and area $\dd A_r$, the dilated set is still written $X$, the spacing becomes $\lambda=h/r\le C\epsilon$,
and $\omega=b\lambda^2\sum_{x\in X}\delta_x$; $f_r$ is $f$ in the new
units. Force balance \eqref{eq:balance2} for $\omega-f_r\,\dd A_r$ is
unchanged, by homogeneity of $\nabla\Phi_s$. By \eqref{eq:abs} and
\eqref{eq:abovescale}, every $C^2$ function $g$ supported in a disk
$B\subset\Sph_r$ of fixed radius satisfies
\begin{equation}\label{eq:weak}
  \Big|\int g\,(\dd\omega-\dd A_r)\Big|\le C_B\epsilon\|g\|_{C^2},
\end{equation}
where $C_B$ depends only on the radius of $B$.

Fix a real radial Schwartz function $W$ on $\R^2$ whose Fourier transform
$\widehat W(k)=\int e^{-\mathrm i k\cdot z}W(z)\,\dd z$ equals $1$ near $0$ and
vanishes for $|k|\ge1$. Then $\int W=1$ and all moments of positive order
vanish. Let $\chi$ be a smooth radial cutoff, $1$ on $[0,1/4]$ and $0$ on
$[1/2,\infty)$, and
\[
  Tg(x)=\int_{\R^2}W(z)\,\chi(h|z|)\,g(\exp_x(\lambda z))\,\dd z ,
\]
with the tangent plane at $x$ identified isometrically with $\R^2$. Define
$\rho$ by $T^*\omega=(1+\rho)\,\dd A_r$. Since $W$ is radial,
$1+\rho(y)=b\sum_{x\in X}W(\exp_y^{-1}x/\lambda)\,\chi(h|\exp_y^{-1}x|/\lambda)\,J(\dist_r(x,y))$
where $\dist_r$ is geodesic distance on $\Sph_r$, $J$ depends only on that distance and $J=1+O(r^2\dist_r(x,y)^2)$.
The function $\rho$ does not depend on $r$, because $r\lambda=h$.

\begin{proposition}[Smoothing]\label{prop:rho}
$\|\rho\|_\infty\le C$, and $\int_B|\rho|\,\dd A_r\le C_B\epsilon$ on
every disk $B\subset\Sph_r$ of fixed radius. Replacing $\omega$ by
$(1+\rho)\,\dd A_r$ changes $\int g\,\dd\omega$ by at most
$C_B\lambda^2\|g\|_{C^2}$ for $g$ supported in $B$. In the original units,
\begin{equation}\label{eq:rho}
  \int_{B(z,w)}|\rho|\,\dd A\le C\epsilon w^2\qquad(r_0\le w\le1).
\end{equation}
\end{proposition}

The proof, in Appendix~\ref{app:lattice}, compares $X$ near each point
with a triangular lattice. Along edge paths through nearly equilateral
triangles the direction error grows linearly and the position error
quadratically in the path length, so within $k$ spacings of a point $X$
matches a lattice up to errors bounded by the local edge stretch and the
missing points, with weights decaying rapidly in $k$. Poisson summation
shows that the smoothed triangular lattice has density exactly one.

Let $V$ be a smooth tangent field supported in a fixed disk, with
derivatives of each order bounded uniformly. Let $\chi_R(\tau)$ be a
smooth cutoff, $1$ for $\tau\le R$ and $0$ for $\tau\ge2R$, with $R$
larger than twice the disk radius plus ten; on spheres of bounded radius
one may also take $\chi_R\equiv1$ and $V$ any smooth field. We take
$\chi_R(\tau)=\chi_1(\tau/R)$ with $\chi_1$ fixed, so that
$|\chi_R^{(j)}|\le C_jR^{-j}$ with $C_j$ independent of $R$. Put
\[
  K(x,y)=\chi_R(|x-y|)\nabla\Phi_s(x-y),\qquad
  B_V(x,y)=K(x,y)\cdot\big(V(x)-V(y)\big),\quad B_V(x,x)=0 .
\]

\begin{proposition}[Close pairs]\label{prop:closepairs}
\begin{equation}\label{eq:closepairs}
  \int\!\!\int B_V\,\dd\omega\,\dd\omega=
  \int\!\!\int B_V(x,y)(1+\rho(x))(1+\rho(y))\,\dd A_r(x)\,\dd A_r(y)
  +o_R(\lambda)+O_R(\lambda^{2-s}\epsilon).
\end{equation}
\end{proposition}

The proof is in Appendix~\ref{app:closepairs}. In normal coordinates at a
site $x$, with $x$ fixed and the integral taken in $y$ alone, the difference
of the two sides is
$b\lambda^{2-s}\sum_{y}S_{A_x}(\exp_x^{-1}y/\lambda)+o_R(\lambda)$, where
$A_x=\nabla V(x)$, $H_A(z)=-z\cdot Az/|z|^{s+2}$ and
$S_A=H_A-(W*W)*H_A$ with $H_A(0)=0$. The function $S_A$ decays rapidly
with its derivatives, so the lattice comparison
(Proposition~\ref{prop:lattice}) replaces the sum by a lattice sum. That sum is linear in $A$ and invariant under rotation
by $\pi/3$, hence a constant times $\tr A=\operatorname{div}V(x)$, and
$\int\operatorname{div}V\,\dd\omega=O(\epsilon)$ by \eqref{eq:weak}, because
$\int\operatorname{div}V\,\dd A_r=0$.

\section{The signed scale and the limit distribution}\label{sec:signed}

In the original units put $\zeta=1+\rho-f$. For $w\in[r_0,1]$ let
\[
  H(w)=\sup_g w^{-2}\Big|\int g\,\zeta\,\dd A\Big| ,
\]
over $g$ supported in a disk of radius $w$ with $|g|\le1$ and Lipschitz
constant at most $1/w$. By \eqref{eq:rho}, $H(w)\le C\epsilon$; by
\eqref{eq:deficit} and Proposition~\ref{prop:rho}, $H(2r_0)\ge c\epsilon$.
Fix $0<p<\min(1,2-s)$ and choose $r\in[r_0,1]$ with
$r^pH(r)\ge\frac12\sup_{[r_0,1]}w^pH(w)$. Put
\[
  \tau=r_0/r\in(0,1],\qquad \delta=H(r),\qquad
  c\,\epsilon\tau^p\le\delta\le C\epsilon,\qquad \lambda\le C\epsilon\tau .
\]
Hence $\lambda/\delta\le C\tau^{1-p}\le C$, while $\lambda^2/\delta\to0$ and
$\lambda^{2-s}\epsilon/\delta\le C\epsilon^{2-s}\tau^{2-s-p}\to0$: the
errors in \eqref{eq:closepairs} are $o_R(\delta)$. Dilate by $1/r$, still
writing $\zeta=1+\rho-f_r$. By \eqref{eq:rho} and the choice of $r$, for
every disk of radius $w\ge\tau$,
\begin{equation}\label{eq:twoscale}
  \int_{B(z,w)}|\zeta|\,\dd A_r\le C\epsilon w^2,\qquad
  \Big|\int g\,\zeta\,\dd A_r\Big|\le C\delta w^{2-p}
\end{equation}
for $g$ as in the definition of $H$ at radius $w$; radii beyond the
sphere's are handled by a bounded partition of unity. For $w\ge1$ the
signed bound also holds for $\omega-f_r\,\dd A_r$ and tests with
$\|\nabla^jg\|\le w^{-j}$, $j\le2$, uniformly in $w$: the smoothing
error of Proposition~\ref{prop:rho} for such a test is at most
$C\lambda^2w^{-2}\cdot w^2=C\lambda^2$ plus rapidly decaying tails, by the
same proof (the constant $C_B$ there comes only from the area of the
support), and $\lambda^2\le C\delta\le C\delta w^{2-p}$.

Pass to a subsequence with $r\to r_*\in[0,1]$ and center $\Sph_r$ at the
disk where $H(r)$ is nearly attained. If $r_*>0$, identify $\Sph_r$ with
$\Sph_{r_*}$ by dilation; if $r_*=0$, use normal coordinates to pass to
$\R^2$.

\begin{proposition}\label{prop:limit}
Let $0<p<a<1$. The functionals $g\mapsto\delta^{-1}\int g\,\zeta\,\dd A_r$
are bounded on $C^a$ functions with support in a fixed compact set,
uniformly in $N$. A subsequence converges, on every compactly supported
test of class $C^{a'}$ with $a'>a$ and so on every compactly supported
Lipschitz test, to a distribution $\xi$ on the limit space, continuous for
the $C^a$ norm on tests supported in a fixed compact set. There is a
compactly supported Lipschitz function $g_*$ with $\xi(g_*)\ne0$; in
particular $\xi\ne0$. In the plane, for every
disk of radius $w\ge1$ and every $g$ supported there with $|g|\le1$ and
Lipschitz constant at most $1/w$, $|\xi(g)|\le Cw^{2-p}$. On a limiting
sphere $\xi(1)=0$.
\end{proposition}

The proof is in Appendix~\ref{app:compact}. It decomposes a H\"older
test dyadically down to the scale $\tau$, using the signed bound of
\eqref{eq:twoscale} on each scale and the absolute bound below $\tau$;
nonvanishing comes from the nearly maximizing tests at radius $1$.

In the planar limit the signed bound survives only at radii $w\ge1$: the ratio
$\tau=r_0/r\in(0,1]$ need not tend to $0$, and below $\tau$ only the absolute
bound is available, whose normalized size $\epsilon/\delta$ may diverge.

\section{Linearization and the two limits}\label{sec:limit}

Let $V$, $\chi_R$, $K$ and $B_V$ be as in Section~\ref{sec:smoothing};
on a limiting sphere take $\chi_R\equiv1$.
Integrals of $K$ against a smooth density are principal values when $s\ge1$.
Since $K$ is antisymmetric, $2\iint V(x)\cdot K(x,y)\,\dd\omega\,\dd\omega=\iint B_V\,\dd\omega\,\dd\omega$,
the diagonal omitted.

\begin{proposition}[Linearization]\label{prop:linear}
The local part of twice the force tested against $V$,
\[
  \int\!\!\int B_V\,\dd\omega\,\dd\omega-2\int V(x)\cdot\Big(\int K(x,y)f_r(y)\,\dd A_r(y)\Big)\dd\omega(x),
\]
equals
\begin{equation}\label{eq:linear}
  2\int\zeta(y)\Big(\int K(x,y)\cdot V(x)f_r(x)\,\dd A_r(x)\Big)\dd A_r(y)+o_R(\delta).
\end{equation}
\end{proposition}

The proof is in Appendix~\ref{app:linear}: replace $\omega$ by
$(f_r+\zeta)\,\dd A_r$ using \eqref{eq:closepairs} and
Proposition~\ref{prop:rho}, expand, and show with \eqref{eq:twoscale} that
the quadratic term $\iint B_V\zeta\zeta$ is $o_R(\delta)$; the condition
$p<2-s$ enters here.

\medskip\noindent\textbf{The sphere.} Suppose $r_*>0$. With
$\chi_R\equiv1$ the local part is the whole force, which vanishes by
\eqref{eq:balance2}. Dividing \eqref{eq:linear} by $2\delta$ and passing to
the limit, with $f_r\to1$ smoothly,
\[
  \xi\Big(y\mapsto\int\nabla\Phi_s(x-y)\cdot V(x)\,\dd A_{r_*}(x)\Big)=0
\]
for every smooth tangent field $V$ on $\Sph_{r_*}$, the integral taken as a
principal value when $s\ge1$; equivalently, $V(x)$ may be replaced by
$V(x)-V(y)$, since by symmetry the subtracted term integrates to zero. For $V=\nabla Y$ with
$Y$ a spherical harmonic of degree $j\ge1$, integration by parts and the
Funk--Hecke formula turn the test into
$4\pi j(j+1)\,r_*^{s}\,a_{j,s}\,Y$, where
\[
  a_{j,s}=\frac{2^{1-s}}{2-s}\cdot\frac{(s/2)_j}{s\,(2-s/2)_j}>0\qquad(j\ge1),
\]
with rising factorials and the limiting value $a_{j,0}=1/(2j(j+1))$
(Lemma~\ref{lem:eigen}). Hence $\xi(Y)=0$ for all nonconstant harmonics.
Since $\xi(1)=0$ and harmonic expansions of smooth functions converge in
$C^\infty$, $\xi$ vanishes on smooth functions, hence on their $C^a$
closure, which contains the Lipschitz function $g_*$ of
Proposition~\ref{prop:limit}. This contradicts $\xi(g_*)\ne0$.

\medskip\noindent\textbf{The plane.} Suppose $r_*=0$.
\nopagebreak

\begin{proposition}[Planar Liouville step]\label{prop:plane}
Let $V$ be a Schwartz vector field on $\R^2$ whose components have
vanishing moments of all degrees at most $3$, and put
\[
  LV(y)=\lim_{\varepsilon\to0}\int_{|x-y|>\varepsilon}\nabla\Phi_s(x-y)\cdot V(x)\,\dd x .
\]
Then $\xi(LV)=0$, where $\xi$ is extended to functions with
$|\nabla^jG(y)|\le C(1+|y|)^{-s-5-j}$, $j\le1$, by a dyadic partition
of unity. Consequently $\xi$ is a tempered distribution whose Fourier
transform is supported at the origin, so $\xi$ is a polynomial, and
$\xi=0$.
\end{proposition}

The proof is in Appendix~\ref{app:plane}. First, for compactly supported
$V$, the part of the force beyond the cutoff $\chi_R$ is bounded by
$O(\delta R^{-s-3-p})$, using moments corrected exactly against $\omega$
and the signed bound on large disks; combined with \eqref{eq:linear} this
gives $|\xi(L_RV)|\le C_VR^{-s-3-p}$, where $L_R$ is $L$ with its kernel cut off by
$\chi_R$ (Lemma~\ref{lem:LR}), and $R\to\infty$ gives $\xi(LV)=0$.
Second, the Fourier multiplier of $L$ off the origin is
\[
  (LV)^\wedge(k)=-\mathrm i\,\pi2^{1-s}\frac{\Gamma(1-s/2)}{\Gamma(1+s/2)}\,|k|^{s-2}\,k\cdot\widehat V(k),
\]
nonzero for $-2<s<2$, so every Schwartz function with Fourier transform
in $C_c^\infty(\R^2\setminus\{0\})$ is some $LV$. Third, a polynomial
$P\ne0$ of degree $m$ gives $\xi(g(\cdot/R))\asymp R^{2+m}$ for a suitable
$g$, contradicting the bound $O(R^{2-p})$ of Proposition~\ref{prop:limit}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If the theorem fails, Sections~\ref{sec:overview} to~\ref{sec:signed}
produce $\xi\ne0$ on a sphere or on the plane. On a sphere $\xi=0$ by the
paragraph above; in the plane $\xi=0$ by Proposition~\ref{prop:plane}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:packing}]
By Theorem~\ref{thm:main}, $\dist(X)\le(1-c_s)h_N$, and $\dist_N^*/h_N\to1$,
which gives the first bound. A pair at geodesic distance $\theta$ has chord
$2\sin(\theta/2)$, which increases with $\theta$. So the minimal chord of $X$ is
$2\sin(\dist(X)/2)\le\dist(X)\le(1-c_s)h_N$, while the largest minimal chord of
$N$ points is $2\sin(\dist_N^*/2)=(1+o(1))h_N$. This gives the second.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:vortex}]
Corollary~\ref{cor:vortex} follows from the reduction before it.
\end{proof}

\section{Formal verification}\label{sec:verification}

Theorem~\ref{thm:main} is proved in Lean~4, from the definitions and with
no further hypotheses (\texttt{Gap.\allowbreak mainTheorem}).
Corollaries~\ref{cor:packing} and~\ref{cor:vortex}
(\texttt{Gap.\allowbreak corPacking}, \texttt{Gap.\allowbreak corVortex}) are
proved in Lean from one cited input, which is an explicit hypothesis there
(\texttt{Gap.\allowbreak TammesLower}): for every $\varepsilon>0$,
$\dist_N^*\ge(1-\varepsilon)h_N$ for all large $N$. This is the construction of
Habicht and van der Waerden~\cite[equation~(4)]{HabichtvdW51}: $N$ points with
mutual chordal distances at least $1$ fit on a sphere of area
$\frac{\sqrt3}2N+O(N^{2/3})$. The upper bound of Fejes T\'oth is not needed
in these proofs. The file \texttt{Challenge.lean} states the three results with
definitions that use only Mathlib.

Seven more numbered statements have Lean proofs: Propositions~\ref{prop:closepairs} and \ref{prop:linear},
and Lemmas~\ref{lem:delaunay}, \ref{lem:cell}, \ref{lem:lean}, \ref{lem:eigen} and \ref{lem:omega}. Lean works on the unit sphere with a scale $r$ in place
of $\Sph_r$, and states the steps that assume a counterexample for the
sequence of Section~\ref{sec:overview}. For the other eleven, Corollary~\ref{cor:scale},
Propositions~\ref{prop:density}, \ref{prop:euler}, \ref{prop:rho}, \ref{prop:limit}, \ref{prop:plane} and \ref{prop:lattice}, and
Lemmas~\ref{lem:far}, \ref{lem:LR}, \ref{lem:weighted} and \ref{lem:multiplier},
Lean proves narrower forms; the statements as
printed are proved by hand. In its versions of
Propositions~\ref{prop:density} and~\ref{prop:euler} disks are measured by
straight-line distance, and in those of Propositions~\ref{prop:density}
and~\ref{prop:rho} the test functions are smooth functions on space;
these versions are used inside the Lean proof of Theorem~\ref{thm:main} and
are not the printed statements. The narrower forms are enough for
Theorem~\ref{thm:main}, so its Lean proof does not rest on those hand proofs.

The Lean proofs build with Mathlib and use only the standard axioms
(propositional extensionality, choice and quotient soundness). The Lean
files and instructions for checking them accompany the paper.
Figure~\ref{fig:ratio} is not part of any proof. The
fraction $c_s$ and the threshold $N_s$ come from compactness and are not
computed.

\begin{appendices}
\section{The density estimates}\label{app:area}

This appendix proves Proposition~\ref{prop:density}. Throughout, $t=h(1-u)$
with $h\le u\to0$, $Y\supset X$ is a maximal $t$-packing, and all
constants are independent of $N$. For a triangle $T$ of the triangulation
let $e_T=\sum(\ell/t-1)\ge0$, summed over its three side lengths $\ell$,
and let $\theta_T(p)$ be its angle at a vertex $p$. Since each edge lies in
two triangles and contributes to $E_p$ at both ends,
\begin{equation}\label{eq:eT}
  \sum_{T\subset U}e_T\le\sum_{p\in U}E_p\qquad\text{for every set }U\subset\Sph .
\end{equation}

\begin{lemma}\label{lem:delaunay}
For large $N$:
\begin{enumerate}
\item every point of $\Sph$ is at distance less than $t$ from $Y$;
\item every triangle has its vertices on a circle $\partial B(c,R)$ with
$R<t$ and no point of $Y$ in the open disk $B(c,R)$;
\item every edge has length in $[t,2t)$;
\item every angle lies in $(\pi/6-Ch^2,\,5\pi/6+Ch^2)$, every triangle has
area between $ch^2$ and $Ch^2$, and $|\theta_T(p)-\pi/3|\le C(e_T+h^2)$;
\item $k_p\le12$ for all $p$, and $\sum_{p\in Y}(6-k_p)=12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A point at distance at least $t$ from $Y$ could be added to $Y$.
(2) By (1), $Y$ lies in no closed hemisphere, so its convex hull $P$
contains the origin in its interior. Each facet of $P$ lies in a plane
cutting $\Sph$ in a circle $\partial B(c,R)$, the cap $B(c,R)$ lying on
the far side of the plane from the origin; the open cap contains no point
of $Y$ because the plane supports $P$. The points of $Y$ nearest to $c$
are the vertices of the facet, at distance $R$, so $R<t$ by (1). Radial
projection of the facets gives the Delaunay tessellation, and
triangulating each facet by diagonals keeps all vertices of each triangle
on the circle of its facet.
(3) Both ends of an edge lie on a circle of angular radius $R<t$, so the
edge has length at most $2R<2t$; it is at least $t$ by packing.
(4) In the plane of the facet the vertices lie on a circle of Euclidean
radius $\sin R$, and a side of geodesic length $\ell$ has chord
$2\sin(\ell/2)$. By the sine rule for the planar chord triangle, the angle
$\alpha$ opposite that side satisfies
$\sin\alpha=\sin(\ell/2)/\sin R\ge\sin(t/2)/\sin t=1/(2\cos(t/2))>1/2$, so
$\alpha\in(\pi/6,5\pi/6)$. The spherical triangle with the same vertices
has the same side lengths, and for triangles of diameter $O(h)$ whose
angles are bounded away from $0$ and $\pi$, the spherical angles differ
from the planar angles of a Euclidean triangle with the same side lengths
by $O(h^2)$; the same holds for the chord triangle, whose sides are
$\ell(1+O(h^2))$. This gives the angle bounds and the area bounds. Planar
angles are smooth functions of the side lengths near $(1,1,1)$, where
they equal $\pi/3$, and are bounded elsewhere; this gives the last
bound.
(5) The angles at $p$ sum to $2\pi$ and each exceeds $\pi/6-Ch^2$, so
$k_p<12/(1-Ch^2)$, that is $k_p\le12$ once $N$ is large. Euler's formula $V-E+F=2$ with $3F=2E$ gives
$\sum_pk_p=2E=6V-12$.
\end{proof}

Let $V_p=\{q\in\Sph:\dist(q,p)\le\dist(q,z)\text{ for all }z\in Y\}$ be the
Voronoi cell of $p$, $a_p=|V_p|/t^2$, and
$M_p=\int_{V_p}\exp_p^{-1}(q)\,\dd A(q)\in T_p\Sph$ its first moment in
normal coordinates. Put $\beta_p=h^2+\sum_{T\ni p}e_T$ and
$G(k)=\frac k4\tan\frac\pi k$, so $G(6)=b$. Writing $G(k)=\frac\pi4
\phi(\pi/k)$ with $\phi(x)=\tan x/x=1+x^2/3+2x^4/15+\cdots$, a series with
positive coefficients, one sees that $G$ is strictly decreasing and
strictly convex on $[3,\infty)$; in particular $G'(6)<0$ and
\begin{equation}\label{eq:kappa1}
  \kappa_1=\min_{3\le k\le12,\ k\ne6}\big(G(k)-G(6)-G'(6)(k-6)\big)>0 .
\end{equation}

\begin{lemma}[Stable Fejes T\'oth inequality]\label{lem:cell}
There are $c_0,\varepsilon_0,C>0$ such that for large $N$ and all $p\in Y$:
\begin{enumerate}
\item $a_p-b-G'(6)(k_p-6)\ge c_0E_p-Ch^2$;
\item $|a_p-b|\le C\beta_p$ and $|M_p|\le Ch^3\beta_p$;
\item if $\sum_{T\ni p}e_T\le\varepsilon_0$, then $k_p=6$ and no edge at $p$
is an added diagonal.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Reduction to a planar polygon.} $V_p$ is a spherically convex
polygon, contained in $B(p,t)$ by Lemma~\ref{lem:delaunay}(1), whose sides
lie on the bisectors of $p$ and its \emph{genuine} neighbors, the ends of
the edges at $p$ of the untriangulated Delaunay tessellation. Let $k'_p$
be their number and $m_p=k_p-k'_p$ the number of added diagonals at $p$.
The gnomonic projection $\pi_p(q)=q/(q\cdot p)-p$ onto $T_p\Sph$ maps
great circles to lines. It maps the bisector of $p$ and $z$ to the line
$\{v:v\cdot n_z=\tan(\dist(z,p)/2)\}$, where $n_z$ is the unit vector
toward $z$: the image line passes through $\tan(\dist(z,p)/2)n_z$, the
image of the midpoint, and is symmetric under the reflection in $\R n_z$,
which preserves the bisector and commutes with $\pi_p$. Hence
$\pi_p(V_p)=\{v:v\cdot n_z\le\tan(\dist(z,p)/2)\}$, intersected over the
genuine neighbors, is a convex polygon with $k'_p$ sides inside the disk of
radius $\tan t$, where the area element of the sphere is
$(1+|v|^2)^{-3/2}\dd v$. Therefore
\begin{equation}\label{eq:Ap}
  a_p\ge(1-Ch^2)A_p\ge A_p-Ch^2,\qquad A_p=|t^{-1}\pi_p(V_p)|\le C,
\end{equation}
and $t^{-1}\pi_p(V_p)=Q(\sigma):=\{v:v\cdot n_i\le\sigma_i,\ 1\le i\le k'_p\}$
with $\sigma_i=\tan(\dist(z_i,p)/2)/t\ge\dist(z_i,p)/(2t)\ge\frac12$.
Order the normals by angle and let $\gamma_i\in(0,\pi)$ be the gaps between
consecutive ones, so $\sum\gamma_i=2\pi$ (the gaps are less than $\pi$
since $Q(\sigma)$ is bounded). The area of $Q(\sigma)$ is nondecreasing in
each $\sigma_i$. The polygon $Q(\frac12,\dots,\frac12)$ is circumscribed
about the disk of radius $\frac12$, every line touching it, so
\begin{equation}\label{eq:circ}
  |Q(\tfrac12,\dots,\tfrac12)|=\frac14\sum_i\tan\frac{\gamma_i}{2}\ge
  G(k'_p)
\end{equation}
by convexity of $\tan$ on $(0,\pi/2)$. Put
$E'_p=\sum_{\text{genuine }z}(\dist(z,p)/t-1)$. Each summand of $E_p$ is at
most $1$ by Lemma~\ref{lem:delaunay}(3), so $E_p\le E'_p+m_p$,
$E'_p\le k'_p\le12$, and $\sigma_i-\frac12\ge\frac12(\dist(z_i,p)/t-1)$.

\emph{Proof of (1).} We show $A_p-G(6)-G'(6)(k'_p-6)\ge c_1E'_p$. Then,
by \eqref{eq:Ap} and $G'(6)<0$,
\[
  a_p-b-G'(6)(k_p-6)\ge c_1E'_p+|G'(6)|\,m_p-Ch^2\ge c_0E_p-Ch^2,
  \qquad c_0=\min(c_1,|G'(6)|).
\]
If $k'_p\ne6$, then $3\le k'_p\le12$ and \eqref{eq:circ},
\eqref{eq:kappa1} give $A_p-G(6)-G'(6)(k'_p-6)\ge\kappa_1\ge\kappa_1E'_p/12$.
Let $k'_p=6$. The minimum of $\frac14\sum\tan(\gamma_i/2)$ over six gaps in
$[0,\pi)$ with sum $2\pi$ and $\max_i|\gamma_i-\pi/3|\ge\eta_1$ is attained
(the function is continuous on this set and tends to infinity only as some
$\gamma_i\to\pi$) and, by strict
convexity, equals $G(6)+\kappa_2$ with $\kappa_2=\kappa_2(\eta_1)>0$. In that
case $A_p-G(6)\ge\kappa_2\ge\kappa_2E'_p/6$. Otherwise all gaps are within
$\eta_1$ of $\pi/3$. Let $j$ maximize $\sigma_j-\frac12=:e$, so
$E'_p\le2\sum_i(\sigma_i-\frac12)\le12e$, and let $Q^\theta$ be $Q$ with
supports $\frac12$ except $\frac12+\theta$ at index $j$. Then
$|Q^\theta|-|Q^0|=\int_0^\theta L(\theta')\,\dd\theta'$, where $L(\theta')$ is
the length of the $j$-th side of $Q^{\theta'}$. For the regular normals,
$L(\theta')=\frac1{\sqrt3}-\frac{2\theta'}{\sqrt3}\ge\frac{0.8}{\sqrt3}$ on
$[0,\frac1{10}]$, because the adjacent sides meet the $j$-th side at
interior angle $2\pi/3$ and the other three lines stay at positive distance
from it. The side length depends continuously on the normals and on
$\theta'$ in this compact range, so for $\eta_1$ small
$L\ge\frac{1}{2\sqrt3}$ on $[0,\frac1{10}]$. By monotonicity and
\eqref{eq:circ},
\[
  A_p\ge|Q^{\min(e,1/10)}|\ge G(6)+\frac{\min(e,1/10)}{2\sqrt3}
  \ge G(6)+c\,E'_p,
\]
using $E'_p\le12e$ if $e\le\frac1{10}$ and $E'_p\le6$ otherwise.

\emph{Proof of (3).} If $\sum_{T\ni p}e_T\le\varepsilon_0$, each triangle
at $p$ has all angles within $C(\varepsilon_0+h^2)$ of $\pi/3$ by
Lemma~\ref{lem:delaunay}(4), so six of them fill the angle $2\pi$ at $p$
and $k_p=6$ once $\varepsilon_0$ is small and $N$ large. If an edge $pz$
were an added diagonal, the two triangles on its sides would have all four
vertices on one circle, so in the plane of that circle the quadrilateral
they form would be cyclic and its angles at the two vertices other than
$p,z$ would sum to $\pi$. Those planar angles are within
$C(\varepsilon_0+h^2)$ of $\pi/3$, a contradiction.

\emph{Proof of (2).} If $\sum_{T\ni p}e_T>\varepsilon_0$ then
$|a_p-b|\le C\le C\beta_p/\varepsilon_0$ and
$|M_p|\le|V_p|\,t\le Ch^3\le Ch^3\beta_p/\varepsilon_0$. Otherwise, by (3),
$p$ has six genuine neighbors $z_1,\dots,z_6$ in cyclic order and $V_p$ is
the spherical hexagon whose vertices are the circumcenters of the six
triangles at $p$. In normal coordinates at $p$ divided by $t$, put
$w_i=\exp_p^{-1}(z_i)/t$. Then $|w_i|=\dist(z_i,p)/t$, and the angle from
$w_i$ to $w_{i+1}$ is $\theta_{T_i}(p)$, which is within $C(e_{T_i}+h^2)$
of $\pi/3$. After a rotation, $|w_i-e^{\mathrm i(i-1)\pi/3}|\le C\beta_p$
for all $i$. The circumcenter of the spherical triangle
$p,z_i,z_{i+1}$ is the point equidistant from its vertices; in these
coordinates distances to the origin are exact and other distances are
distorted by a factor $1+O(h^2)$, so it lies within $O(h^2)$ of the planar
circumcenter $c(w_i,w_{i+1})$ of $0,w_i,w_{i+1}$. The map $c$ is smooth near
the regular position, where it gives the vertices $c_i^0$ of the regular
hexagon with inradius $\frac12$. Hence the scaled cell is bounded by six
arcs, each within $O(h^2)$ of the segment joining consecutive points
$c_i$, with $|c_i-c_i^0|\le C\beta_p$. The regular hexagon has area
$\sqrt3/2=b$ and first moment $0$, and area and first moment of a polygon
are Lipschitz in its vertices. Including the area element $1+O(h^2)$ of
normal coordinates, $|a_p-b|\le C\beta_p$ and
$|M_p|\le Ct^3\beta_p$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:density}]
\emph{The total bound \eqref{eq:Dtotal}.} The cells $V_p$ tile $\Sph$, so
$t^2\sum_pa_p=4\pi=bh^2N$. By Lemma~\ref{lem:cell}(1) and
$\sum_p(k_p-6)=-12$,
\[
  4\pi\ge t^2\Big(b|Y|+12|G'(6)|+c_0\sum_pE_p-Ch^2|Y|\Big).
\]
Since $t^2=h^2(1-u)^2$ and $|Y|\le Ch^{-2}$, this gives
$bh^2(|Y|-N)+c_0h^2\sum_pE_p\le4\pi((1-u)^{-2}-1)+Ch^2\le Cu$, using
$u\ge h$. Both terms on the left are nonnegative multiples of the two
parts of $\D(\Sph)$.

\emph{The basic identity.} Let $g$ be an $l$-test supported in $B(z,l)$.
Only cells with $p\in B(z,l+t)$ meet its support, and there are at most
$C(l/h)^2$ of them. In normal coordinates at $p$ the function
$g\circ\exp_p$ has second derivatives $O(l^{-2})$ on $|v|\le t$, and
$\dd A=(1+O(|v|^2))\dd v$, so
$\int_{V_p}g\,\dd A=g(p)|V_p|+\nabla g(p)\cdot M_p+O(l^{-2}h^4)$. Summing
and writing $|V_p|=t^2a_p$,
\begin{equation}\label{eq:basic}
  \int g(\dd\mu-\dd A)=h^2\sum_pg(p)(b-a_p)-bh^2\sum_{p\in Y\setminus X}g(p)
  -\sum_p\nabla g(p)\cdot M_p+O(ul^2+h^2),
\end{equation}
where $h^2a_p(1-(1-u)^2)=O(uh^2)$ per cell was moved into the error.

Every term of the three sums in \eqref{eq:basic} carries $g(p)$ or
$\nabla g(p)$, so only $p\in B(z,l)$ contribute. Triangles at such $p$
have their vertices in $B(z,l+2t)\subset B^+=B(z,3l)$, since $t<h\le l$.

\emph{The absolute bound \eqref{eq:abs}.} By Lemma~\ref{lem:cell}(2),
\eqref{eq:eT} and $|\nabla g|\le l^{-1}$, the three sums in
\eqref{eq:basic} are bounded by
\[
  Ch^2\sum_{p\in B(z,l)}\beta_p+\D(B^+)+C\frac{h^3}{l}\sum_{p\in B(z,l)}\beta_p
  \le C\big(h^2l^2+\D(B^+)+h^3l\big),
\]
because $h^2\sum_{p}\beta_p\le Ch^2l^2+3h^2\sum_{T\subset B^+}e_T\le
Ch^2l^2+3\D(B^+)$. This is \eqref{eq:abs}.

\emph{The signed bound \eqref{eq:signed}.} Let $g\ge0$. By
Lemma~\ref{lem:cell}(1),
\[
  h^2\sum_pg(p)(b-a_p)\le|G'(6)|\,h^2\sum_pg(p)(k_p-6)-c_0h^2\sum_pg(p)E_p+Ch^2l^2 .
\]
With $c=\min(c_0,b)$ the second term and the sum over $Y\setminus X$ in
\eqref{eq:basic} together are at most $-c\int g\,\dd\D$. For the degree
term use the angle sum at each vertex and the angle excess of each
triangle:
\[
  \frac\pi3(k_p-6)=\sum_{T\ni p}\Big(\frac\pi3-\theta_T(p)\Big),\qquad
  \sum_{p\in T}\Big(\frac\pi3-\theta_T(p)\Big)=-|T| .
\]
Fix a vertex $p_T$ of each triangle. Then
\[
  \frac\pi3\sum_pg(p)(k_p-6)=-\sum_Tg(p_T)|T|
  +\sum_T\sum_{p\in T}\big(g(p)-g(p_T)\big)\Big(\frac\pi3-\theta_T(p)\Big).
\]
The first sum is at most $|B^+|\le Cl^2$ in absolute value. In the second,
only triangles with a vertex in $B(z,l)$ contribute,
$|g(p)-g(p_T)|\le2t/l$ and $|\theta_T(p)-\pi/3|\le C(e_T+h^2)$, over at most
$C(l/h)^2$ triangles in $B^+$; by \eqref{eq:eT} it is at most
$C(h/l)(h^{-2}\D(B^+)+l^2)$. Multiplying by $h^2$, the degree term is
$O(h^2+(h/l)\D(B^+))$, and the moment term of \eqref{eq:basic} is bounded as
in the absolute case by $C(h^3l+(h/l)\D(B^+))$. This is \eqref{eq:signed}.
\end{proof}

The same proof applies to bounded families of tests rescaled from a fixed
one, with constants depending on the family. For tests at scale $l\asymp1$
the right side of \eqref{eq:abs} is $O(u)$, so $\mu\to\dd A$ weakly.

\section{Euler's formula selects a scale}\label{app:euler}

This appendix proves Proposition~\ref{prop:euler}. The combinatorial core
is the following statement, proved in Lean
(Section~\ref{sec:verification}).

\begin{lemma}[\texttt{PackingPartition.obstruction}]\label{lem:lean}
Let $I$, $A$ and $\mathcal V$ be finite sets with $A$ nonempty, let
$\kappa:\mathcal V\to\mathbb Z$ with $\sum_v\kappa(v)=12$, and for every
$F:I\to A$ let $\mathrm{lab}_F:\mathcal V\to I$. Let
$\mathcal N:I\to2^I$ with $i\notin\mathcal N(i)$ and
$j\in\mathcal N(i)\iff i\in\mathcal N(j)$, and let
$\mathrm{cost}:I\times I\times A\times A\to[0,\infty)$ satisfy
$\mathrm{cost}(i,j,a,a')=\mathrm{cost}(j,i,a',a)$. Let $q\in\R$ with
$q\,|\mathcal N(i)|<\frac12$ for all $i$. Suppose that for all $F$ and $i$,
\[
  \Big|\sum_{v:\,\mathrm{lab}_F(v)=i}\kappa(v)\Big|\le\frac12+
  \sum_{j\in\mathcal N(i)}\mathrm{cost}(i,j,F(i),F(j)).
\]
Then there are $i\in I$ and $F:I\to A$ with
$\sum_{a\in A}\sum_{j\in\mathcal N(i)}\mathrm{cost}(i,j,a,F(j))\ge q\,|A|$.
\end{lemma}

The proof in Lean chooses the offsets one center at a time
(\texttt{PackingPartition.choose}): if every average were below $q$, each
new center could take an offset whose costs to all earlier neighbors are
below $q$, so all boundary costs would be below $q$, every class charge
(the sum of the degree deficits $6-k_p$ over the class, not an electric charge)
would have absolute value below $1$, hence be $0$, contradicting the total $12$.

\begin{proof}[Proof of Proposition~\ref{prop:euler}]
Let $w\in[h,w_*]$ and suppose $D(w)<\eta h/w$, where $\eta$ and $w_*$ are
chosen below. Then
\begin{equation}\label{eq:smallD}
  h^2\sum_{p\in B(z,w)}E_p\le\D(B(z,w))<\eta hw\qquad(z\in\Sph).
\end{equation}

\emph{Centers and offsets.} Let $I=Z\subset\Sph$ be a maximal
$w$-separated set. The disks $B(z,w)$ cover $\Sph$, and for $w_*$ small
each $z$ has at most $M_0$ other centers within distance $5w$, with $M_0$
absolute; let $\mathcal N(z)$ be this set. Let $M=\lceil w/h\rceil$ and
$A=\{jw/(10M):0\le j\le M\}$. For $F:Z\to A$ assign each $p\in Y$ to a
center minimizing $\dist(p,z)+F(z)$, ties broken by a fixed order of $Z$;
this is $\mathrm{lab}_F$ on $\mathcal V=Y$, with $\kappa(p)=6-k_p$, so
$\sum\kappa=12$ by Lemma~\ref{lem:delaunay}. Let $C_z(F)$ be the class of
$z$. A center within $w$ of $p$ exists, so each $p\in C_z(F)$ has
$\dist(p,z)\le\frac{11}{10}w$.

\emph{The angle bound.} Let $q_z(F)=\sum_{p\in C_z(F)}(6-k_p)$. By the
angle sum at each vertex,
\[
  \frac\pi3q_z(F)=\sum_{p\in C_z(F)}\sum_{T\ni p}\Big(\theta_T(p)-\frac\pi3\Big).
\]
Triangles with all three vertices in $C_z(F)$ contribute their areas, in
total at most $|B(z,4w)|\le16\pi w^2$. Every other triangle meeting
$C_z(F)$ lies in $B(z,\frac{11}{10}w+2t)\subset B(z,4w)$, contributes at most $3C_2(e_T+h^2)$ by
Lemma~\ref{lem:delaunay}(4), and there are at most $C(w/h)^2$ such
triangles. Hence
\[
  \frac\pi3|q_z(F)|\le C_3w^2+3C_2\sum_{T\text{ straddling }C_z(F)}e_T,
\]
where $T$ straddles $C_z(F)$ if it has vertices in $C_z(F)$ and in another
class. Such a $T$ has a vertex in some $C_{z'}(F)$, and then
$\dist(z,z')\le\frac{22}{10}w+2t<5w$ (recall $t<h\le w$), so $z'\in\mathcal N(z)$.

\emph{Near ties.} For $z\ne z'$ put $\varphi_{z,z'}(x)=\dist(x,z)-\dist(x,z')$, a
$2$-Lipschitz function with $\varphi_{z',z}=-\varphi_{z,z'}$. If $T$ has
vertices $p\in C_z(F)$ and $p'\in C_{z'}(F)$, the minimizing property gives
$\varphi_{z,z'}(p)+F(z)-F(z')\le0\le\varphi_{z,z'}(p')+F(z)-F(z')$. The
vertices of $T$ are within $2t$ of each other, so at the first vertex
$p_T$ of $T$ in a fixed order of $Y$,
\begin{equation}\label{eq:tie}
  |\varphi_{z,z'}(p_T)+F(z)-F(z')|\le4t\le4h .
\end{equation}
Let $\mathcal T(z,z')$ be the set of triangles contained in
$B(z,4w)\cap B(z',4w)$ and define
\[
  \mathrm{cost}(z,z',a,a')=\frac{9C_2}{\pi}\sum_{T\in\mathcal T(z,z')}
  e_T\,\mathbf 1\big[|\varphi_{z,z'}(p_T)+a-a'|\le4h\big].
\]
It is nonnegative and symmetric. Every triangle straddling $C_z(F)$ and
$C_{z'}(F)$ lies in $\mathcal T(z,z')$ and satisfies \eqref{eq:tie}, so the
angle bound gives
\[
  |q_z(F)|\le\frac3\pi C_3w^2+\sum_{z'\in\mathcal N(z)}\mathrm{cost}(z,z',F(z),F(z'))
  \le\frac12+\sum_{z'\in\mathcal N(z)}\mathrm{cost}(z,z',F(z),F(z'))
\]
once $\frac3\pi C_3w_*^2\le\frac12$.

\emph{Average costs.} Fix $z$, $F$ and $z'\in\mathcal N(z)$. For each $T$
the offsets $a\in A$ with $|\varphi_{z,z'}(p_T)+a-F(z')|\le4h$ lie in an
interval of length $8h$; consecutive offsets differ by
$w/(10M)\ge h/20$ because $M\le2w/h$, so there are at most $161$ of them,
out of $|A|\ge w/h$. By \eqref{eq:eT}, a cover of $B(z,4w)$ by $C_4$ disks
of radius $w$, and \eqref{eq:smallD},
\[
  \frac1{|A|}\sum_{a\in A}\mathrm{cost}(z,z',a,F(z'))\le
  \frac{9C_2}{\pi}\cdot\frac{161h}{w}\sum_{p\in B(z,4w)}E_p\le
  \frac{9C_2}{\pi}\cdot\frac{161h}{w}\cdot\frac{C_4\eta w}{h}=C_5\eta .
\]

\emph{Conclusion.} Take $q=1/(4M_0)$, so $q|\mathcal N(z)|\le\frac14$.
Lemma~\ref{lem:lean} gives $z$ and $F$ with
\[
  \frac1{|A|}\sum_{a\in A}\sum_{z'\in\mathcal N(z)}\mathrm{cost}(z,z',a,F(z'))\ge q,
\]
while the average cost bound gives at most $M_0C_5\eta$. This is
impossible when $\eta<1/(4M_0^2C_5)$. Hence $D(w)\ge\eta h/w$ for all
$w\in[h,w_*]$.
\end{proof}

\section{Comparison with the triangular lattice}\label{app:lattice}

This appendix proves Proposition~\ref{prop:rho}. For $y\in\Sph_r$ let
$\Lambda_y$ be the unit triangular lattice in the tangent plane at $y$,
scaled by $\lambda$, with a point at $\exp_y^{-1}$ of a vertex $y_0$ of $Y$
nearest to $y$ and a basis vector along a straightened edge at $y_0$, that
is, along the chord $\exp_y^{-1}(y_1)-\exp_y^{-1}(y_0)$ for a neighbor $y_1$. For dyadic
$k\ge1$ put
\[
  F_k(y)=k^2\lambda^2+\sum_{T\cap B(y,C_1k\lambda)\ne\varnothing}e'_T
  +\#\big((Y\setminus X)\cap B(y,C_1k\lambda)\big),
\]
where $e'_T$ is the sum of $|\ell/\lambda-1|$ over the sides $\ell$ of the
triangle $T$ and $C_1=13$.

\begin{proposition}[Lattice comparison]\label{prop:lattice}
Let $\psi$ be smooth on $\R^2$, or on $\R^2\setminus\{0\}$ when $y\in X$,
with $|\psi(v)|+|\nabla\psi(v)|\le C_A(1+|v|)^{-A}$ for every $A$, for all
$v$ when $y\notin X$ and for $|v|\ge\frac12$ when $y\in X$. Let
$\psi=\sum_{k}\psi_k$ be a smooth dyadic decomposition, $\psi_1$
supported in $|v|\le2$ and $\psi_k$ in $k/2\le|v|\le2k$. Then for every $A$
and $k\lambda\le c_1$,
\[
  \Big|\sum_{x\in X}\psi_k\big(\exp_y^{-1}x/\lambda\big)-
  \sum_{q\in\Lambda_y}\psi_k(q/\lambda)\Big|\le C_Ak^{-A}F_k(y),
\]
the origin omitted from both sums when $y\in X$. Moreover, on every disk
$B$ of fixed radius and for $k\lambda\le c_1$,
\[
  \int_BF_k\,\dd A_r\le C_Bk^2\epsilon,\qquad
  \lambda^2\sum_{x\in X\cap B}F_k(x)\le C_Bk^2\epsilon .
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:lattice}]
We work on $\Sph_r$,
$r_0\le r\le1$, where the triangulation of Appendix~\ref{app:area} has
edges of length at least $\lambda(1-u)$ and covering radius less than
$\lambda$. Fix $y\in\Sph_r$ and dyadic $k\ge1$ with $k\lambda\le c_1\le1/30$, and
let $\Psi(q)=\exp_y^{-1}(q)/\lambda\in\R^2$ be scaled normal coordinates,
used on $\Psi^{-1}(B(0,15k))$, which contains every vertex of a triangle
meeting $\Psi^{-1}(B(0,12k))$. We write $|\cdot|$ for the Euclidean norm in
these coordinates. We take $C_1=13$ in the definition of $F_k$, so $F_k(y)$
bounds $e'_T$ for every triangle $T$ meeting $\Psi^{-1}(B(0,12k))$ and the
number of points of $Y\setminus X$ there. Let $y_0$ be a vertex of $Y$
nearest to $y$; then $|\Psi(y_0)|<1$, and $y_0=y$ if $y\in X$.

\emph{Step 1: geometry of the chart.} The sphere $\Sph_r$ has curvature
$r^2\le1$, so on $\Psi^{-1}(B(0,15k))$ the metric in the coordinates $\Psi$
is $\lambda^2(\delta_{ij}+O(k^2\lambda^2))$ and the Christoffel symbols are
$O(k\lambda^2)$ in scaled units. Consequently (a) the distance of two
points divided by $\lambda$ differs from $|\Psi(q)-\Psi(q')|$ by a factor
$1+O(k^2\lambda^2)$; (b) the image under $\Psi$ of a geodesic arc of length
$O(\lambda)$ has curvature $O(k\lambda^2)$, so its tangent at either end
makes an angle $O(k\lambda^2)$ with its chord; and (c) angles measured in
the chart differ from true angles by $O(k^2\lambda^2)$.

\emph{Step 2: straightened triangles.} For a triangle $T$ meeting
$\Psi^{-1}(B(0,12k))$ let $\widetilde T$ be the planar triangle with the
images of its vertices. By (a) and the definition of $e'_T$, the sides of
$\widetilde T$ are within $CF_k(y)$ of $1$; hence, if $F_k(y)$ is small,
its angles are within $C_6F_k(y)$ of $\pi/3$. At a vertex $p$ with
$|\Psi(p)|\le10k$ the geodesic triangles around $p$ have positive angles
summing to $2\pi$, at least $\pi/7$ each. By (b) and (c) each edge
direction at $\Psi(p)$ moves by $O(k^2\lambda^2+k\lambda^2)\le CF_k$ under
straightening, which is much smaller than $\pi/7$. So the straightened
triangles at $\Psi(p)$ keep their cyclic order and their angles at
$\Psi(p)$ sum to exactly $2\pi$. Six angles within $C_6F_k$ of $\pi/3$ are
then needed, and
\begin{equation}\label{eq:deg6}
  k_p=6\qquad\text{for every vertex $p$ with $|\Psi(p)|\le10k$, if $F_k(y)\le\kappa$.}
\end{equation}

\emph{Step 3: walks.} Assume $F_k(y)\le\kappa$ in Steps 3--5. Let $\theta_*$ be the direction of a fixed
straightened edge at $\Psi(y_0)$ and let
$\Lambda'=\Psi(y_0)+\Lambda_0$, where $\Lambda_0$ is the unit triangular
lattice with basis $e^{\mathrm i\theta_*},e^{\mathrm i(\theta_*+\pi/3)}$.
Thus $\Lambda'=\lambda^{-1}\Lambda_y$. Let $p_0=y_0,p_1,\dots,p_n$ be an
edge path with all $|\Psi(p_i)|\le10k$, and let $\theta_i$ be the direction
of $\Psi(p_{i+1})-\Psi(p_i)$. Its \emph{lattice shadow} is defined by
$\theta^0_0=\theta_*+j_0\pi/3$, where the edge $p_0p_1$ is the $j_0$-th edge
counterclockwise from the fixed edge at $p_0$, and
$\theta^0_i=\theta^0_{i-1}+\pi+j_i\pi/3$, where $p_ip_{i+1}$ is the $j_i$-th edge
counterclockwise from $p_ip_{i-1}$ at $p_i$; the shadow walk is
$q_0=\Psi(y_0)$, $q_{i+1}=q_i+e^{\mathrm i\theta^0_i}$, so $q_i\in\Lambda'$.
Since the straightened edge $p_{i-1}p_i$ has direction $\theta_{i-1}$ at
$p_{i-1}$ and $\theta_{i-1}+\pi$ at $p_i$, we have
$\theta_i=\theta_{i-1}+\pi+(\text{sum of $j_i\le5$ consecutive angles at }p_i)$,
so $|\theta_i-\theta^0_i|\le|\theta_{i-1}-\theta^0_{i-1}|+5C_6F_k$ and
$|\theta_i-\theta_i^0|\le5C_6(i+1)F_k$. Since the steps have length
$1+O(F_k)$,
\begin{equation}\label{eq:walk}
  |\Psi(p_n)-q_n|\le\sum_{i<n}\big(\big||\Psi(p_{i+1})-\Psi(p_i)|-1\big|+|\theta_i-\theta_i^0|\big)
  \le C_7(n+1)^2F_k(y).
\end{equation}

\emph{Step 4: short paths.} Every vertex $p$ with $|\Psi(p)|\le4k$ is joined
to $y_0$ by an edge path of length at most $C_8k$ inside
$\Psi^{-1}(B(0,10k))$. Indeed, move the segment from $\Psi(y_0)$ to
$\Psi(p)$ slightly so that it avoids the images of all other vertices. The
geodesic triangles meeting its preimage, in their order along it, form a
chain in which consecutive triangles share an edge; delete loops, so that
no triangle occurs twice. Each lies within
distance $3$ of the segment in the chart, and they have disjoint interiors
of area at least $c$, so there are at most $C(k+1)$ of them; walking along
their vertices gives the path.

\emph{Step 5: the matching.} Let $C_9=C_7(C_8+11)^2$ and suppose
$k^2F_k(y)\le\kappa_0$, where $\kappa_0\le\kappa$ and $C_9\kappa_0\le\frac14$.
For a vertex $p$ with $|\Psi(p)|\le4k$ let $\iota(p)$ be the endpoint of the
shadow of a path from Step~4. By \eqref{eq:walk},
$|\Psi(p)-\iota(p)|\le C_9k^2F_k\le\frac14$. Two choices of the path give
lattice points within $\frac14$ of $\Psi(p)$, hence the same point, so
$\iota$ is well defined. Distinct vertices have images at distance at least
$\frac34$, by separation and (a), so $\iota$ is injective. Every
$q\in\Lambda'$ with $|q|\le3k$ lies in the image: follow a shortest lattice
path from $q_0$ to $q$, of length at most $8k+2$, in the graph, choosing at
each vertex the edge whose shadow is the next lattice step; this is possible
by \eqref{eq:deg6}, and by \eqref{eq:walk} the walk stays within $\frac14$
of the lattice path, so it ends at a vertex $p$ with $\iota(p)=q$. If $y\in
X$ then $\iota(y)=0$.

\emph{Step 6: the shell sums.} If $k^5F_k(y)\le\kappa_0$, the map $\iota$
matches the points of $X$ and of $\Lambda'$ in the support of $\psi_k$, up
to the points of $Y\setminus X$, each within $C_9k^2F_k$ of its partner.
Hence the difference in Proposition~\ref{prop:lattice} is at most
\[
  Ck^2\cdot\sup|\nabla\psi_k|\cdot C_9k^2F_k+\#\big((Y\setminus X)\cap
  \Psi^{-1}(B(0,4k))\big)\sup|\psi_k|\le C_Ak^{4-A}F_k(y),
\]
the supremum of $|\nabla\psi_k|$ taken over the $\frac14$-neighborhood of
the support, where it is $O(k^{-A})$; when $y\in X$ the origin is matched to
itself and omitted from both sums, the remaining points lie in
$|v|\ge\frac34$, and the segments to their partners stay in
$|v|\ge\frac12$, where the bound on $\psi$ and $\nabla\psi$ is assumed. If
$k^5F_k(y)>\kappa_0$, both sums (without the origin when $y\in X$, so
over $|v|\ge\frac12$) are at most $Ck^2\sup|\psi_k|\le C_Ak^{2-A}
\le C_Ak^{7-A}F_k(y)/\kappa_0$. Renaming $A$ gives the first claim.

\emph{Step 7: averages.} For a side of length $\ell\ge\lambda(1-u)$ with
$t_r=t/r$, we have $|\ell/\lambda-1|\le(\ell/t_r-1)+2u$, so
$e'_T\le e_T+6u$. Let $B$ be a disk of fixed radius $\rho_B\ge\frac12$
and $B^+$ its $1$-neighborhood. A triangle contributes to $F_k(y)$ only for
$y$ in a set of area $O(k^2\lambda^2)$, and to $F_k(x)$ for $O(k^2)$ sites
$x$. In the original units $B^+$ lies in a disk of radius $3\rho_Br\ge r_0$, so by \eqref{eq:eT} and \eqref{eq:abovescale},
\[
  \lambda^2\sum_{T\subset B^+}e'_T+\lambda^2\#\big((Y\setminus X)\cap B^+\big)
  \le r^{-2}\Big(C\,\D(B(z,4\rho_Br))+Cu\rho_B^2r^2\Big)\le C_B\epsilon .
\]
Hence $\int_BF_k\,\dd A_r\le C_Bk^2(\lambda^2+\epsilon)\le C_Bk^2\epsilon$, and
likewise $\lambda^2\sum_{x\in X\cap B}F_k(x)\le C_Bk^2\epsilon$.
\end{proof}

In Proposition~\ref{prop:rho} only shells with $k\lambda\le c_1$ are needed:
the cutoff $\chi(h|z|)$ restricts the smoothing to distances below
$1/(2r)$, and the shells with $k\lambda>c_1$ contribute
$O(\sum_{k>c_1/\lambda}k^{2-A})=O(\lambda^{A-3})$ by separation and the decay
of $W$.

\begin{proof}[Proof of Proposition~\ref{prop:rho}]
Separation gives $\|\rho\|_\infty\le C$. By Poisson summation,
$b\sum_{q\in\Lambda}W(q-v)=\widehat W(0)=1$ for every translate and
rotation of the unit triangular lattice $\Lambda$, because its nonzero
dual vectors have length at least $4\pi/\sqrt3>1$. Hence $\rho(y)$ is the
difference in Proposition~\ref{prop:lattice} for $\psi=bW$, plus
$O(\lambda^2)$ from $\chi$ and $J$, and integrating over $B$ gives the
bound. The replacement bound follows from $g-Tg=O(\lambda^2\|g\|_{C^2})$,
by Taylor's formula and the vanishing first moment of $W$, with rapidly
decaying tails. For \eqref{eq:rho} take $r=w$.
\end{proof}

\section{Compactness of the normalized defects}\label{app:compact}

\begin{proof}[Proof of Proposition~\ref{prop:limit}]
Let $g$ be supported in a fixed compact set, and for dyadic $w_j=2^{-j}$,
$0\le j\le J$, with $w_J\ge\tau>w_{J+1}$, take smooth partitions of unity
$\{\varphi_{j,i}\}$ at scale $w_j$: $O(w_j^{-2})$ functions, each
supported in a disk of radius $w_j$ about $c_{j,i}$, with Lipschitz
constant $O(1/w_j)$ and bounded overlap. Put $g_j=\sum_ig(c_{j,i})\varphi_{j,i}$.
Then
\[
  g_j-g_{j-1}=\sum_{i,i'}\big(g(c_{j,i})-g(c_{j-1,i'})\big)\varphi_{j,i}\varphi_{j-1,i'} ,
\]
with $O(w_j^{-2})$ nonzero terms, coefficients $O(w_j^a\|g\|_{C^a})$, and
products that are admissible tests at radius $w_j$ up to a constant. By
\eqref{eq:twoscale} the pairing of $g_j-g_{j-1}$ with $\zeta/\delta$ is
$O(w_j^{a-p}\|g\|_{C^a})$, and likewise $O(\|g\|_\infty)$ for $g_0$. The
remainder satisfies $|g-g_J|\le Cw_J^a\|g\|_{C^a}$ and pairs with
$|\zeta|/\delta$ to at most $C\tau^a\epsilon\|g\|_{C^a}/\delta\le
C\tau^{a-p}\|g\|_{C^a}$. Summing the geometric series gives the uniform
bound.

For $p<a<a'<1$, bounded sets in $C^{a'}$ are compact in $C^a$, so a
diagonal argument gives a subsequence converging on all $C^{a'}$ tests,
with a limit $\xi$ satisfying $|\xi(g)|\le C\|g\|_{C^a}$. Let $g_N$ be
tests at radius $1$ with $|\delta^{-1}\int g_N\zeta|\ge\frac12$, centered at
the origin. By Arzel\`a--Ascoli a subsequence converges uniformly to a
Lipschitz $g_*$; interpolation between the uniform and Lipschitz norms
gives convergence in $C^a$, so $|\xi(g_*)|\ge\frac12$. The signed bound
passes to the limit for fixed radii $w\ge1\ge\tau$. On a limiting
sphere, $\int\zeta\,\dd A_r=\omega(T1)-\omega(1)=O(\lambda^Ar^{-2})$,
and $\lambda^A/\delta\le C\epsilon^{A-1}\tau^{A-p}\to0$.
\end{proof}

\section{The planar limit}\label{app:plane}

This appendix proves Proposition~\ref{prop:plane}. Here $r\to0$; we use
normal coordinates $v=\Psi_o(x)=\exp_o^{-1}(x)$ on $\Sph_r$ at the chosen center $o$, in
which $\dd A_r\to\dd v$ and the metric tends to the Euclidean one smoothly on
compact sets. Moments are taken in these coordinates.

\subsection{Compactly supported fields}

Let $V$ be a smooth compactly supported vector field on $\R^2$, supported in
$|v|\le\rho_V$, whose components $V^i$ satisfy $\int v^\alpha V^i\,\dd v=0$
for $|\alpha|\le3$. Fix $\beta_0\in C_c^\infty(B(0,2))$, $\beta_0\ge0$,
positive on $B(0,1)$, and define tangent fields $V_r$ on $\Sph_r$ by their
coordinate components
\[
  V_r^i(v)=V^i(v)-\sum_{|\alpha|\le3}c^{\,i}_\alpha v^\alpha\beta_0(v),
\]
with coefficients chosen so that $\int v^{\alpha'}V_r^i\,\dd\omega=0$ for all
$|\alpha'|\le3$, the integrals taken against the point measure $\omega$.
This is a linear system whose matrix
$\big(\int v^{\alpha+\alpha'}\beta_0\,\dd\omega\big)$ tends by \eqref{eq:weak}
to the Gram matrix of the monomials of degree at most $3$ in
$L^2(\beta_0\,\dd v)$, which is positive definite; its right side tends to
$(\int v^{\alpha'}V^i\,\dd v)=0$. Hence the coefficients tend to $0$ and
$V_r\to V$ in $C^\infty$, with supports in $|v|\le\max(\rho_V,2)$.

\begin{lemma}[Far field]\label{lem:far}
Let $R\ge2\max(\rho_V,2)+10$. The far part of the force tested against
$V_r$,
\[
  \mathcal F=\int V_r(x)\cdot\int_{y}\big(1-\chi_R(|x-y|)\big)\nabla\Phi_s(x-y)\,
  \dd(\omega-f_r\,\dd A_r)(y)\,\dd\omega(x),
\]
satisfies $|\mathcal F|\le C_V\,\delta R^{-s-3-p}$ for large $N$.
\end{lemma}

\begin{proof}
By Fubini, $\mathcal F=\int G\,\dd(\omega-f_r\dd A_r)$ with
$G(y)=\int(1-\chi_R(|x-y|))\nabla\Phi_s(x-y)\cdot V_r(x)\,\dd\omega(x)$.
Write $1-\chi_R(\tau)=\sum_{D}\psi_D(\tau)$ over $D=2^mR$, $m\ge0$, with
$\psi_D$ supported in $[D,4D]$ and $|\psi_D^{(j)}|\le C_jD^{-j}$; only
$D\le4/r$ occur, since chordal distances are at most $2/r$. Let $G_D$ be
the corresponding part of $G$. Write $x=x(v)$ for the point of
$\Sph_r\subset\R^3$ with coordinates $v$, and $e_i(v)=\partial_ix(v)$, so
$V_r(x)=\sum_iV_r^i(v)e_i(v)$ and
\[
  G_D(y)=\sum_i\int m_i(v;y)\,V_r^i(v)\,\dd\omega(v),\qquad
  m_i(v;y)=\psi_D(|x(v)-y|)\,\nabla\Phi_s(x(v)-y)\cdot e_i(v).
\]
The map $z\mapsto\psi_D(|z|)\nabla\Phi_s(z)$ on $\R^3$ has derivatives of
order $j$ bounded by $C_jD^{-s-1-j}$. Derivatives of order $l\ge1$ of
$x(v)$, and of order $l$ of $e_i(v)$, are $O(r^{l-1})$ and $O(r^l)$, and
$r\le4/D$ because $\psi_D(|x-y|)\ne0$ forces $D\le|x-y|\le2/r$. By the chain
rule, for $|v|\le\max(\rho_V,2)$, $|\alpha|\le4$ and up to two tangential
derivatives $\nabla_y^\beta$ on $\Sph_r$ (whose second-order part carries an
extra curvature term of size $r\le4/D$ times a first derivative),
\[
  \big|\nabla_y^\beta\partial_v^\alpha m_i(v;y)\big|\le C\,D^{-s-1-|\alpha|-|\beta|}.
\]
Expand $m_i(\cdot;y)$ by Taylor's formula at $v=0$ to order $3$. The
polynomial part integrates to zero against $V_r^i\,\dd\omega$ by the exact
moment conditions, and the remainder is at most $CD^{-s-5}|v|^4$, with the
same bound after $\nabla_y^\beta$ with $D^{-s-5-|\beta|}$. Since
$\omega(\{|v|\le2\rho_V+2\})\le C$ by separation,
\[
  |\nabla_y^\beta G_D(y)|\le C_VD^{-s-5-|\beta|}\qquad(|\beta|\le2).
\]
The function $G_D$ is supported within geodesic distance $CD$ of $o$,
since chordal and geodesic distances are comparable. Thus $G_D/(C_VD^{-s-5})$ is a test at radius $w=CD\ge1$ with
derivatives of order $j\le2$ at most $w^{-j}$, or a bounded sum of such
tests when $CD$ exceeds the radius of $\Sph_r$. The signed bound for
$\omega-f_r\,\dd A_r$ at radii $w\ge1$ (Section~\ref{sec:signed}) gives
$|\int G_D\,\dd(\omega-f_r\dd A_r)|\le C_V\delta D^{-s-3-p}$. Summing over
$D=2^mR$, $m\ge0$, and using $s+3+p>0$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:LR}
$|\xi(L_RV)|\le C_VR^{-s-3-p}$, where
$L_RV(y)=\int\chi_R(|x-y|)\nabla\Phi_s(x-y)\cdot(V(x)-V(y))\,\dd x$ is
supported in $|y|\le2R+\rho_V$.
\end{lemma}

\begin{proof}
Test \eqref{eq:balance2}, in the rescaled form, against $V_r$: since $V_r$
is tangent, $\int V_r(x)\cdot(\cdots)\,\dd\omega(x)=0$. Split
$\nabla\Phi_s=K+(1-\chi_R)\nabla\Phi_s$. Twice the local part is the
expression in Proposition~\ref{prop:linear}, and the far part is
$\mathcal F$. Hence, by \eqref{eq:linear} and Lemma~\ref{lem:far},
\[
  \Big|\frac1\delta\int\zeta(y)\,G_r(y)\,\dd A_r(y)\Big|\le C_VR^{-s-3-p}+o(1),
  \qquad G_r(y)=\int K(x,y)\cdot V_r(x)f_r(x)\,\dd A_r(x).
\]
On $\Sph_r$ the vector $\int K(x,y)\,\dd A_r(x)$ is normal at $y$ by
symmetry, so $G_r(y)=\int K(x,y)\cdot(V_r(x)f_r(x)-V_r(y)f_r(y))\,\dd A_r(x)$,
an absolutely convergent integral. In coordinates centered at $y$ by a
smooth family of rotations, derivatives in $y$ fall on the smooth factors,
so $G_r$ has $C^2$ norms bounded uniformly and converges pointwise, hence
in $C^1$, to $L_RV$ on compact sets, with supports in a fixed compact set.
By Proposition~\ref{prop:limit} and its uniform $C^a$ bound, the left side
tends to $|\xi(L_RV)|$.
\end{proof}

\subsection{Extension and the limit \texorpdfstring{$R\to\infty$}{R to infinity}}

Let $1=\sum_{m\ge0}\phi_m$ be a smooth dyadic partition of unity on $\R^2$
with $\phi_0$ supported in $|y|\le2$, $\phi_m$ in $2^{m-1}\le|y|\le2^{m+1}$,
and $|\nabla\phi_m|\le C2^{-m}$. If $|G(y)|+(1+|y|)|\nabla G(y)|\le
\mathcal M(1+|y|)^{-s-5}$, then $G\phi_m$ is supported in a disk of radius
$2^{m+1}$ with size $O(\mathcal M2^{-m(s+5)})$ and Lipschitz constant
$O(\mathcal M2^{-m(s+5)}2^{-m})$, so Proposition~\ref{prop:limit} gives
$|\xi(G\phi_m)|\le C\mathcal M2^{-m(s+3+p)}$. We set
$\xi(G)=\sum_m\xi(G\phi_m)$; this agrees with $\xi$ on compactly supported
$G$ and satisfies $|\xi(G)|\le C\mathcal M$.

\begin{lemma}\label{lem:weighted}
Let $V$ be a Schwartz vector field whose components have vanishing
moments of degree at most $3$. Then $LV$ is $C^1$ and
$|LV(y)|+(1+|y|)|\nabla LV(y)|\le\mathcal M_V(1+|y|)^{-s-5}$, where
$\mathcal M_V$ is a finite combination of Schwartz seminorms of $V$. If $V$
is compactly supported, the same bound holds for $L_RV$ uniformly in
$R\ge R_0$, and $L_RV=LV$ on $|y|\le R-\rho_V$.
\end{lemma}

\begin{proof}
Since $\nabla\Phi_s$ is odd,
$LV(y)=\int\nabla\Phi_s(z)\cdot(V(y+z)-V(y)\mathbf 1_{|z|<1})\,\dd z$,
absolutely convergent because $|\nabla\Phi_s(z)|=|z|^{-s-1}$ and $s<2$;
differentiating gives $\partial_jLV=L(\partial_jV)$. For $|y|\le2$ the bound
is clear. For $|y|\ge2$ split $LV(y)=I_1+I_2+I_3$ over the regions
$|x|\le|y|/2$; $|x|>|y|/2$ and $|x-y|\ge1$; and $|x-y|<1$. On the first,
$x\mapsto\nabla\Phi_s(x-y)$ has fourth derivatives $O(|y|^{-s-5})$; its Taylor
polynomial of degree $3$ at $0$ integrates against $V$ over $|x|\le|y|/2$
to minus its integral over $|x|>|y|/2$, which is $O(|y|^{-M})$ for every
$M$, so $|I_1|\le C|y|^{-s-5}\int|x|^4|V|+O(|y|^{-M})$. On the second,
$|\nabla\Phi_s(x-y)|\le C(|x|+|y|)$ because $-s-1<1$, and
$|V(x)|=O(|x|^{-M})$, so $|I_2|=O(|y|^{-M})$. On the third,
$|I_3|\le\sup_{B(y,1)}|\nabla V|\int_{|z|<1}|z|^{-s}\,\dd z=O(|y|^{-M})$.
The derivative $\partial_jV$ has vanishing moments of degree at most $4$,
so the same argument with a Taylor polynomial of degree $4$ gives
$|\partial_jLV(y)|\le C|y|^{-s-6}$. For compactly supported $V$ take $R_0\ge2\rho_V+10$, so that
$V(y)=0$ when $|y|\ge R-\rho_V$. For such $y$ the same three-region
argument applies to the kernel $x\mapsto\chi_R(|x-y|)\nabla\Phi_s(x-y)$,
whose derivatives are of the same size because $\chi_R(|x-y|)$ is
nonconstant only where $|x-y|\asymp R\asymp|y|$; the region $I_2$ is
still needed when $|y|<2\rho_V$, with a constant depending on $V$.
\end{proof}

By Lemma~\ref{lem:weighted}, $L_RV-LV$ is supported in $|y|\ge R-\rho_V$
with uniform weighted bounds, so $|\xi(L_RV)-\xi(LV)|\le
C\sum_{2^{m+1}\ge R-\rho_V}2^{-m(s+3+p)}\to0$, and Lemma~\ref{lem:LR} gives
$\xi(LV)=0$ for compactly supported $V$. For a Schwartz field $V$ with
vanishing moments of degree at most $3$, let
$V_n=\beta(\cdot/n)V-\sum_{|\alpha|\le3}c_{n,\alpha}v^\alpha\beta_0$, with
$\beta\in C_c^\infty$ equal to $1$ on $B(0,1)$ and coefficients restoring the
moment conditions; they are $O(n^{-M})$, so $V_n\to V$ in the Schwartz
topology and, by Lemma~\ref{lem:weighted}, $\xi(LV)=\lim\xi(LV_n)=0$.

\subsection{The Fourier multiplier}

\begin{lemma}\label{lem:multiplier}
Let $V$ be a Schwartz field with $\widehat V\in C_c^\infty(\R^2\setminus\{0\})$.
Then $LV$ is a Schwartz function and
\[
  (LV)^\wedge(k)=-\mathrm i\,c'_s\,|k|^{s-2}\,k\cdot\widehat V(k),\qquad
  c'_s=\pi2^{1-s}\frac{\Gamma(1-s/2)}{\Gamma(1+s/2)}>0 .
\]
\end{lemma}

\begin{proof}
Since $\int_0^\infty t^{s/2}e^{-t|z|^2}\,\dd t=\Gamma(1+s/2)|z|^{-s-2}$ for
$s>-2$,
\[
  \nabla\Phi_s(z)=-\frac{1}{\Gamma(1+s/2)}\int_0^\infty t^{s/2}\,z\,e^{-t|z|^2}\,\dd t .
\]
Insert this into the absolutely convergent formula for $LV$ in the proof of
Lemma~\ref{lem:weighted}. The resulting double integral converges
absolutely, because the $t$-integral of its absolute value is
$\Gamma(1+s/2)|z|^{-s-1}|V(y+z)-V(y)\mathbf 1_{|z|<1}|$. The term with
$V(y)$ vanishes by oddness for each $t$, so
$LV=-\Gamma(1+s/2)^{-1}\int_0^\infty t^{s/2}I_t\,\dd t$ with
$I_t(y)=\int ze^{-t|z|^2}\cdot V(y+z)\,\dd z$. Writing
$ze^{-t|z|^2}=-\frac1{2t}\nabla e^{-t|z|^2}$ and integrating by parts,
$I_t=\frac1{2t}e^{-t|\cdot|^2}*\operatorname{div}V$ (the Gaussian is even),
so $\|I_t\|_{L^1}\le Ct^{-2}$; and writing $\operatorname{div}V=\Delta^2Q$
with $Q$ Schwartz, possible because $\widehat V$ vanishes near $0$,
$\|I_t\|_{L^1}=\frac1{2t}\|\Delta^2e^{-t|\cdot|^2}*Q\|_{L^1}\le C$, since $\|\Delta^2e^{-t|\cdot|^2}\|_{L^1}=O(t)$. Hence
$\int_0^\infty t^{s/2}\|I_t\|_{L^1}\,\dd t<\infty$ because $-2<s<2$, and we may
take Fourier transforms under the integral. With
$\widehat{e^{-t|\cdot|^2}}(k)=\frac\pi te^{-|k|^2/(4t)}$,
\[
  \widehat{I_t}(k)=\frac{\mathrm i\pi}{2t^2}e^{-|k|^2/(4t)}\,k\cdot\widehat V(k),
\]
and $\int_0^\infty t^{s/2-2}e^{-|k|^2/(4t)}\,\dd t=(|k|^2/4)^{s/2-1}\Gamma(1-s/2)$.
This gives the formula. The right side lies in
$C_c^\infty(\R^2\setminus\{0\})$, so $LV$ is Schwartz.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Proposition~\ref{prop:plane}]
$\xi(LV)=0$ for Schwartz $V$ with vanishing moments of degree at most $3$
was shown above. Given a real Schwartz function $\psi$ with
$\widehat\psi\in C_c^\infty(\R^2\setminus\{0\})$, put
$\widehat V(k)=\mathrm i\,k\,\widehat\psi(k)/(c'_s|k|^s)$. Then
$\widehat V(-k)=\overline{\widehat V(k)}$, so $V$ is a real Schwartz field;
all its moments vanish because $\widehat V$ vanishes near $0$; and $LV=\psi$
by Lemma~\ref{lem:multiplier}. Hence $\xi(\psi)=0$, and by linearity also
for complex $\psi$.

The distribution $\xi$ is tempered. Indeed, with a translated partition of
unity $1=\sum_{n\in\mathbb Z^2}\phi(\cdot-n)$, $\phi$ supported in $B(0,2)$,
Proposition~\ref{prop:limit} at radius $w=2$ gives
$|\xi(G\phi(\cdot-n))|\le C\sup_{B(n,2)}(|G|+|\nabla G|)$, which is summable
in $n$ for Schwartz $G$. This extension agrees with the dyadic one used
above, because both are continuous in the Schwartz topology and agree on
$C_c^\infty$. So $\widehat\xi$ is a tempered distribution
vanishing on $C_c^\infty(\R^2\setminus\{0\})$, hence supported at $0$, hence
a finite combination of derivatives of the delta function. Therefore
$\xi$ is given by a polynomial $P$.

Suppose $P\ne0$, of degree $m$ with leading homogeneous part $P_m$, and
choose $g\in C_c^\infty(B(0,1))$ with $\int P_mg\ne0$. The test
$g(\cdot/R)/(\|g\|_\infty+\|\nabla g\|_\infty)$ is admissible at radius $R$,
so $|\xi(g(\cdot/R))|\le C_gR^{2-p}$ by Proposition~\ref{prop:limit}. But
\[
  \xi(g(\cdot/R))=R^2\int P(Rv)g(v)\,\dd v=R^{2+m}\int P_mg+O(R^{1+m}),
\]
which grows at least like $R^2$. Hence $P=0$: $\xi$ vanishes on smooth
compactly supported functions, hence on their $C^a$ closure, which
contains the Lipschitz function $g_*$ of Proposition~\ref{prop:limit}. This
contradicts $\xi(g_*)\ne0$.
\end{proof}

\section{The external field}\label{app:field}

\begin{lemma}\label{lem:eigen}
For $j\ge1$ and a spherical harmonic $Y_j$ of degree $j$ on $\Sph$,
$\int\Phi_s(x-y)Y_j(y)\,\dd A(y)=4\pi a_{j,s}Y_j(x)$, with $a_{j,s}$ as in
Section~\ref{sec:limit}. In particular $a_{1,s}=2^{1-s}/((2-s)(4-s))$, and
$a_{j,s}>0$ for all $j\ge1$ and $-2<s<2$.
\end{lemma}

\begin{proof}
By the Funk--Hecke formula (see \cite{BHS19}), the left side is
$4\pi a_{j,s}Y_j(x)$ with
\[
  a_{j,s}=\frac12\int_{-1}^1\Phi_s\big(\sqrt{2-2t}\big)P_j(t)\,\dd t .
\]
Let $s\ne0$ and $F(t)=(2-2t)^{-s/2}$, so $F^{(j)}(t)=2^j(s/2)_j(2-2t)^{-s/2-j}$.
By Rodrigues' formula $P_j=\frac1{2^jj!}\frac{\dd^j}{\dd t^j}(t^2-1)^j$ and $j$
integrations by parts, whose boundary terms vanish because they are
$O((1-t)^{1-s/2})$ at $t=1$,
\[
  \int_{-1}^1FP_j=\frac{(s/2)_j}{j!}2^{-s/2-j}\int_{-1}^1(1-t)^{-s/2}(1+t)^j\,\dd t
  =\frac{(s/2)_j}{j!}2^{1-s}\,B(j+1,1-s/2)=\frac{2^{2-s}(s/2)_j}{(2-s)(2-s/2)_j},
\]
and dividing by $2s$ gives $a_{j,s}$. For $j\ge1$ the constant in
$\Phi_0=\lim_{s\to0}(|z|^{-s}-1)/s$ integrates to zero, so
$a_{j,0}=\lim_{s\to0}a_{j,s}=1/(2j(j+1))$. For $0<s<2$ all factors are
positive; for $-2<s<0$ the negative factor $s/2$ of $(s/2)_j$ cancels the
sign of $s$ and the other factors are positive.
\end{proof}

\begin{lemma}\label{lem:omega}
Along the sequence, $\Omega_N\to0$.
\end{lemma}

\begin{proof}
Test \eqref{eq:balance} against $P_xv$ for a fixed unit vector $v$ and sum
over $x$. Since $\nabla\Phi_s$ is odd,
\[
  \frac1{N^2}\sum_{x\ne y}P_xv\cdot\nabla\Phi_s(x-y)=
  \frac1{2N^2}\sum_{x\ne y}(P_xv-P_yv)\cdot\nabla\Phi_s(x-y),
\]
whose summands are $O(|x-y|^{-s})$ because $|P_xv-P_yv|\le2|x-y|$. By
separation at scale $h$ and counting points in dyadic shells, pairs with
$|x-y|<\varrho$ contribute $O(\varrho^{2-s})$ uniformly in $N$ when $s>0$,
and trivially $O(\varrho^2)$ when $s\le0$. The normalized counting measure
converges to normalized area by Proposition~\ref{prop:density}, so the sum
tends to $\frac12\iint(P_xv-P_yv)\cdot\nabla\Phi_s(x-y)\,\dd\sigma\,\dd\sigma$,
$\sigma$ the normalized area. This is the limit as $\varrho\to0$ of
$\iint_{|x-y|>\varrho}P_xv\cdot\nabla\Phi_s(x-y)\,\dd\sigma\,\dd\sigma$, which is
$0$, because $\int_{|x-y|>\varrho}\nabla\Phi_s(x-y)\,\dd\sigma(y)$ is parallel to
$x$ by symmetry. Also $\frac1N\sum_xP_x\to\int P_x\,\dd\sigma(x)=\frac23I$.
Hence $(\frac23I+o(1))\Omega_N=o(1)$, with $o(1)$ independent of $\Omega_N$,
and $\Omega_N\to0$.
\end{proof}

\emph{Absorbing the field.} Let $\ell(y)=-\Omega\cdot y/a_{1,s}$ and
$f=1+\ell$. By Lemma~\ref{lem:eigen} the potential
$U_f(x)=\int\Phi_s(x-y)f(y)\,\dd A(y)$ equals a constant minus
$4\pi\Omega\cdot x$ on $\Sph$, so its surface gradient is $-4\pi P_x\Omega$.
The surface gradient of $U_f$ at $x$ is also
$P_x\lim_{\varepsilon\to0}\int_{|x-y|>\varepsilon}\nabla\Phi_s(x-y)f(y)\,\dd A(y)$:
the contribution of $f(x)$ on a cap centered at $x$ is normal by symmetry,
and after subtracting it the integrand is $O(|x-y|^{-s})$, integrable; the
identity itself follows by writing $U_f(Qx)=\int\Phi_s(x-y)f(Qy)\,\dd A(y)$
for rotations $Q$ and differentiating in $Q$. On the other hand
\eqref{eq:balance} gives $P_x\int_{y\ne x}\nabla\Phi_s(x-y)\,\dd\mu(y)=
\frac{4\pi}NP_x\sum_{y\ne x}\nabla\Phi_s(x-y)=-4\pi P_x\Omega$. Subtracting
gives \eqref{eq:balance2}. Under dilation by $1/r$ both terms gain the
factor $r^{s-1}$, so \eqref{eq:balance2} holds on $\Sph_r$ for
$\omega-f_r\,\dd A_r$ before any limit is taken. This matters when $s<1$: a
field left in the equation would be multiplied by $r^{s-1}$, which is unbounded
as $r\to0$.

\section{Close pairs}\label{app:closepairs}

This appendix proves Proposition~\ref{prop:closepairs}.

\begin{proof}[Proof of Proposition~\ref{prop:closepairs}]
By the definition
of $\rho$, the right side of \eqref{eq:closepairs} without error terms is
$\iint(T\otimes T)B_V\,\dd\omega\,\dd\omega$, where $T\otimes T$ smooths both
variables; unlike $B_V$, the smoothed kernel is nonzero on the diagonal.
So the difference of the two sides is $\int\mathrm{row}(x)\,\dd\omega(x)$ with
\[
  \mathrm{row}(x)=\int\big(B_V-(T\otimes T)B_V\big)(x,y)\,\dd\omega(y),
\]
the integral including the term $y=x$, where $B_V(x,x)=0$. The kernel
$B_V$ is supported where one variable lies in the support of $V$ and
$|x-y|\le2R$, and $|B_V(x,y)|\le C_R|x-y|^{-s}$, which is integrable since
$s<2$. The smoothing kernels decay faster than any power in units of
$\lambda$, so by separation the rows with $x$ outside a fixed enlarged disk
$B'$ are $O_{A,R}(\lambda^A)$.

\emph{Row expansion.} Fix $x\in X\cap B'$, an orthonormal frame at $x$,
and $z_y=\exp_x^{-1}(y)/\lambda$. Let $A_x=\nabla V(x)$, the covariant
derivative in that frame, and for a $2\times2$ matrix $A$ let
\[
  H_A(z)=-\frac{z\cdot Az}{|z|^{s+2}},\qquad S_A=H_A-(W*W)*H_A,
\]
with $H_A(0)=0$ in discrete sums, so $S_A(0)=-((W*W)*H_A)(0)$; the
convolutions are planar. The function $H_A$ is homogeneous of degree $-s$
and smooth away from $0$; since $W*W$ has mass one and vanishing moments,
Taylor expansion shows that $S_A$ and all its derivatives decay faster than
any power of $|z|$, and $S_A$ is smooth on $\R^2\setminus\{0\}$. We claim
\begin{equation}\label{eq:row}
  \mathrm{row}(x)=b\lambda^{2-s}\sum_{y\in X}S_{A_x}(z_y)+o_R(\lambda)
\end{equation}
uniformly for $x\in X\cap B'$, the sum restricted to $|z_y|\le c/\lambda$.

Let $K_0=\lambda^{-a}$ with a fixed small $a>0$. \emph{Far pairs.} At
distances $d\ge K_0\lambda$ in a bounded region the derivatives of order $j$ of
$B_V$ in either variable are $O_{j,R}(d^{-s-j})$. Taylor expansion in the
two exponential variables through order $J-1$, the vanishing moments of $W$
on displacements below $d/4$, and the rapid decay of $W$ beyond, bound
$B_V-(T\otimes T)B_V$ by $C_{J,R}\lambda^{-s}(1+d/\lambda)^{|s|-J}$. On the
region where a displacement exceeds $d/4$ the singular integral is handled
by the bounded density of the displaced point with rapidly decaying
tails: for $s\ge0$ the part with relative distance below one is bounded
using $\int_{|z|<1}|z|^{-s}\,\dd z<\infty$, and its complement by mass; for
$s<0$ the kernel grows only polynomially. Summing over $y$ by separation,
the far part of the row is $O(\lambda^{2-s}K_0^{2+|s|-J})=o_R(\lambda)$ for
$J$ large; the same holds for the far part of the planar sum in
\eqref{eq:row}.

\emph{Near pairs.} For $|z|\le K_0$, in normal coordinates scaled by
$\lambda$, the leading part of $B_V$ is $\lambda^{-s}H_{A_x}$. With both
arguments of norm at most $4K_0$ the error is at most
$C_R\lambda^{-s}\lambda K_0|z_1-z_2|^{-s}$: the chord map and the field differ
from their first-order parts, in the difference quotient, by
$O_R(\lambda K_0)$, and the normal component of the derivative of $V$ drops
out against a tangent difference. In these coordinates the smoothing
density based at $z_i$ is
$W(z-z_i)+O_{J,R}(\lambda^2K_0^2(1+|z-z_i|)^{-J})$ on this disk, by radiality,
the metric error $O(\lambda^2K_0^2)$ and the Jacobian at each base point;
since $W$ is even, the two smoothings combine into convolution with $W*W$.
The integral of $|z_1-z_2|^{-s}$ against the displacement densities is
$O(1+K_0^{|s|})$, the unsmoothed distances are bounded below by separation,
and there are $O(K_0^2)$ terms, so the near error in the row is
$C_R\lambda^{2-s}\lambda K_0^{4+|s|}=o_R(\lambda)$ once $a(4+|s|)<2-s$. This
proves \eqref{eq:row}.

\emph{The lattice sum.} By Proposition~\ref{prop:lattice} applied at the
site $x$ to $S_{A_x}$, which is smooth away from the origin and, with its
first derivative, decays rapidly on $|v|\ge\frac12$ (the range required
there when $y\in X$; near the origin $S_{A_x}$ may be unbounded), replacing $\sum_yS_{A_x}(z_y)$ by the sum
over the unit triangular lattice $\Lambda$ through the origin, aligned as in
Proposition~\ref{prop:lattice}, costs $\sum_kC_Ak^{-A}F_k(x)$; the origin term
$S_{A_x}(0)$ is the same on both sides. The functional
$\mathcal L(A)=\sum_{q\in\Lambda}S_A(q)$ is linear, depends only on the
symmetric part of $A$, and, since $W$ is radial, satisfies
$\mathcal L(Q^{\top}AQ)=\mathcal L(A)$ for the rotation $Q$ by $\pi/3$, a
symmetry of $\Lambda$. Rotation by $\theta$ acts on traceless symmetric
matrices as rotation by $2\theta$, which has no fixed vector for
$\theta=\pi/3$; hence $\mathcal L(A)=\kappa_s\tr A$ for a constant $\kappa_s$.
The same holds for every rotated lattice, with the same constant. Therefore
\[
  \int\mathrm{row}\,\dd\omega=b\lambda^{2-s}\kappa_s\int\operatorname{div}V\,\dd\omega
  +O\Big(\lambda^{2-s}\sum_kk^{-A}\lambda^2\!\!\sum_{x\in X\cap B'}F_k(x)\Big)+o_R(\lambda)
\]
(the number of sites in $B'$ is $O(\lambda^{-2})$). By
Proposition~\ref{prop:lattice} the middle term is $O_R(\lambda^{2-s}\epsilon)$,
and $\int\operatorname{div}V\,\dd\omega=\int\operatorname{div}V\,(\dd\omega-\dd A_r)=O(\epsilon)$
by \eqref{eq:weak}. This proves \eqref{eq:closepairs}. The diagonal term
$S_A(0)=-((W*W)*H_A)(0)$ is itself a multiple of $\tr A$, because $W*W$ is
radial; it contributes to $\kappa_s$ but not to the structure of the
argument.
\end{proof}

\section{Linearization}\label{app:linear}

This appendix proves Proposition~\ref{prop:linear}.

\begin{proof}[Proof of Proposition~\ref{prop:linear}]
\emph{Replacement.} The inner integral $\int K(x,y)f_r(y)\,\dd A_r(y)$ is used
only through its tangential part, which is smooth in $x$ with bounded
derivatives on the fixed disk: in normal coordinates centered at $x$, the
contribution of $f_r(x)$ is normal by symmetry, and after subtracting it
the integrand and its derivatives in the center are $O_R(|x-y|^{-s})$. By
Proposition~\ref{prop:rho}, replacing $\omega$ by $(1+\rho)\,\dd A_r=(f_r+\zeta)\,\dd A_r$
in the second term costs $O_R(\lambda^2)=o(\delta)$, and by
\eqref{eq:closepairs}, with errors $o_R(\delta)$ as shown in
Section~\ref{sec:signed}, the same replacement in the first term costs
$o_R(\delta)$.

\emph{Expansion.} With symmetric truncation at the diagonal, the term
$\iint B_Vf_rf_r$ equals $2\iint V(x)\cdot K(x,y)f_r(x)f_r(y)$ and cancels
against the corresponding part of the second term. Since $B_V$ is symmetric
and $K$ antisymmetric, the mixed terms give
\[
  2\iint K(x,y)\cdot\big(V(x)-V(y)\big)f_r(x)\zeta(y)
  -2\iint V(x)\cdot K(x,y)f_r(y)\zeta(x)=2\iint K(x,y)\cdot V(x)f_r(x)\zeta(y),
\]
after exchanging $x$ and $y$ in the second integral. What remains is the
quadratic term $\iint B_V\zeta\zeta$. The inner linear test
$y\mapsto\int K(x,y)\cdot V(x)f_r(x)\,\dd A_r(x)$ has bounded $C^2$ norms and
converges smoothly for smoothly converging $V$ and $f_r$: subtract
$V(y)f_r(y)$ inside, whose pairing with $K$ vanishes by tangential oddness,
and differentiate in centered coordinates; the remaining singularity has
order at most $s<2$.

\emph{The quadratic term.} Decompose $B_V$ into smooth dyadic annuli in
$|x-y|$ of radii $w$ up to $O_R(1)$. For fixed $x$, the annular piece is,
as a function of $y$, bounded by $C_Rw^{-s}$ with Lipschitz constant
$C_Rw^{-s-1}$. For $w\ge\tau$, the signed bound in \eqref{eq:twoscale} in
$y$ and then the absolute bound in $x$ over the fixed disk give
\[
  C_R\,\epsilon\,\delta\sum_{\tau\le w\lesssim R}w^{2-s-p}=O_R(\epsilon\delta)=o_R(\delta),
\]
since $2-s-p>0$. The pairs with $|x-y|\lesssim\tau$ are estimated in
absolute value. For $s>0$, split the inner integral at $\sqrt\epsilon\,\tau$:
using $|\zeta|\le C$ below and $\int_{B(x,\tau)}|\zeta|\le C\epsilon\tau^2$ above,
it is $O_R(\epsilon^{1-s/2}\tau^{2-s})$; for $s\le0$ it is $O_R(\epsilon\tau^{2-s})$.
Integrating against $|\zeta(x)|$ over the fixed disk multiplies by
$O_R(\epsilon)$. Dividing by $\delta\ge c\epsilon\tau^p$ leaves
$O_R(\epsilon^{1-s/2}\tau^{2-s-p})$ or $O_R(\epsilon\tau^{2-s-p})$, both $o(1)$
because $p<2-s$ and $\tau\le1$. This proves \eqref{eq:linear}. The argument
does not need the absolute mass $\epsilon$ to be comparable to the signed
defect $\delta$.
\end{proof}

\end{appendices}


\begin{thebibliography}{99}\small
\bibitem{BKMS26} D. Bilyk, L. Kryvonos, R. W. Matzke and E. B. Saff,
Energy, polarization, and separation of greedy sequences for Riesz and
Green kernels, preprint, \href{https://arxiv.org/abs/2604.14326}{arXiv:2604.14326}, 2026.
\bibitem{BHS19} S. V. Borodachov, D. P. Hardin and E. B. Saff,
\emph{Discrete Energy on Rectifiable Sets}, Springer, New York, 2019.
\bibitem{BDS14} J. S. Brauchart, P. D. Dragnev and E. B. Saff, Riesz
external field problems on the hypersphere and optimal point separation,
\emph{Potential Anal.} \textbf{41} (2014), 647--678.
\bibitem{Dahlberg78} B. E. J. Dahlberg, On the distribution of Fekete
points, \emph{Duke Math. J.} \textbf{45} (1978), 537--542.
\bibitem{Dragnev02} P. D. Dragnev, On the separation of logarithmic
points on the sphere, in \emph{Approximation Theory X}, Vanderbilt Univ.
Press, Nashville, TN, 2002, 137--144.
\bibitem{DragnevSaff07} P. D. Dragnev and E. B. Saff, Riesz spherical
potentials with external fields and minimal energy points separation,
\emph{Potential Anal.} \textbf{26} (2007), 139--162.
\bibitem{Etayo26} U. Etayo, Elliptic Fekete points: separation, Riesz
energies, and polynomial conditioning, preprint,
\href{https://arxiv.org/abs/2610.41660}{arXiv:2610.41660}, 2026.
\bibitem{FejesToth43} L. Fejes T\'oth, \"Uber eine Absch\"atzung des
k\"urzesten Abstandes zweier Punkte eines auf einer Kugelfl\"ache
liegenden Punktsystems, \emph{Jber. Deutsch. Math.-Verein.} \textbf{53}
(1943), 66--68.
\bibitem{HabichtvdW51} W. Habicht and B. L. van der Waerden, Lagerung von
Punkten auf der Kugel, \emph{Math. Ann.} \textbf{123} (1951), 223--234.
\bibitem{JXY26} M. Ji, T. Xie and W. Yang, Separation and covering for
extremal Riesz configurations on the sphere, preprint,
\href{https://hexagonmath.org/abs/2612.12433v1}{hexagon:2612.12433v1}, 2026.
\bibitem{KSS07} A. B. J. Kuijlaars, E. B. Saff and X. Sun, On separation
of minimal Riesz energy points on spheres in Euclidean spaces,
\emph{J. Comput. Appl. Math.} \textbf{199} (2007), 172--180.
\bibitem{NewtonSakajo} P. K. Newton and T. Sakajo, Point vortex
equilibria and optimal packings of circles on a sphere,
\emph{Proc. R. Soc. A} \textbf{467} (2011), 1468--1490.
\bibitem{RSZ94} E. A. Rakhmanov, E. B. Saff and Y. M. Zhou, Minimal
discrete energy on the sphere, \emph{Math. Res. Lett.} \textbf{1}
(1994), 647--662.
\bibitem{RSZ95} E. A. Rakhmanov, E. B. Saff and Y. M. Zhou, Electrons on
the sphere, in \emph{Computational Methods and Function Theory 1994}
(Penang), World Scientific, Singapore, 1995, 293--309.
\end{thebibliography}
\end{document}